\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp near-one bounds for quantum XOR games and rounding for binary affine games},
 pdfauthor={Shiwei Chen},
 pdfsubject={Operator space relaxations and quantum questions}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\K}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\nc}{\mathrm{nc}}
\newcommand{\os}{\mathrm{os}}
\newcommand{\me}{\mathrm{me}}
\newcommand{\qa}{\mathrm{qa}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\tp}{\mathsf T}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bell}{\mathcal B_{\Phi}}
\newcommand{\rowg}{\mathsf R}
\newcommand{\colg}{\mathsf C}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\begin{document}

\title[Sharp near-one bounds for quantum XOR games]
 {Sharp near-one bounds for quantum XOR games\\
  and rounding for binary affine games}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 30, 2026}

\begin{abstract}
For quantum XOR games we determine the worst loss near bias one in
rounding the Regev--Vidick relaxations to entangled strategies.
A deficit of \(\eps\) in the noncommutative or operator space relaxation
costs \(O(\eps\log(2/\eps))\) in maximally entangled or unrestricted
finite-dimensional bias, respectively. For each small \(\eps\) we
give a finite game of noncommutative bias at least \(1-\eps\)
and commuting bias at most \(1-c\eps\log(1/\eps)\).
The upper bounds use signs of matrix sums and mixed Chebyshev
moments. For the converse, independent changes of basis force low
Gaussian degrees into spans of odd words. Cancellation at the empty
word gives a positive cost at each dyadic scale for general vector
states. The noncommutative premise also gives unentangled bias at
least \(1-O((\log(2/\eps))^{-1/7})\), with attainment at one.
For binary affine tests on quantum questions, commuting success
\(1-\eps\) gives finite-dimensional entangled value at least
\(1-O(\sqrt{\eps\log(2/\eps)})\). For quantum XOR games, perfect
commuting play implies perfect play in the finite-dimensional closure.
This gives a negative answer to Harris's question about equivalence
with Connes' embedding problem.
\end{abstract}

\maketitle

\section{The comparisons at bias one}\label{sec:intro}

Suppose a relaxation of a two-player game gives bias arbitrarily close
to one. Can the players make their probability of losing arbitrarily
small, uniformly in the question dimension? For XOR games with classical
questions, the estimate of Cleve, H{\o}yer, Toner and Watrous
\cite[Theorem 8]{CHTW} gives a square-root loss in passing from
entangled to classical play. With quantum questions the choice of
relaxation and the allowed entanglement both matter. The family
\(T_n\) of Regev and Vidick has entangled bias one and noncommutative
bias \(1/\sqrt n\) \cite[Examples 4.9 and 4.13]{RV}. Thus even the
perfect endpoint depends on which comparison one makes.

\subsection{Games and relaxations}
The question spaces \(\A,\B\) are finite-dimensional complex Hilbert
spaces. A referee draws a hidden index \(j\) with probability \(p_j\)
and sends the two parts of a density matrix \(\rho_j\) on
\(\A\otimes\B\). Identify an answer bit \(a\) with \((-1)^a\).
The referee in an XOR game requires the product sign
\(s_j\in\{-1,1\}\). The game matrix is
\[
 M=\sum_j p_j s_j\rho_j,\qquad M=M^*,\qquad
 \|M\|_1=\Tr |M|\le 1.
\]
Conversely, every such \(M\) is obtained by using its spectral
decomposition and splitting any unused probability equally between
two copies of the same state with opposite signs. All traces are
unnormalized unless indicated. Inner products are linear on the right.

An observable is a self-adjoint unitary. For observables \(A,B\)
on the questions and respective auxiliary spaces, and a shared unit
vector \(\xi\) on those auxiliary spaces, write
\[
 K_\xi(A,B)=(I\otimes\bra{\xi})(A\otimes B)(I\otimes\ket{\xi}).
\]
We group tensor factors by their labels, leaving canonical
permutations and spectator identities implicit. The bias, twice the
success probability minus one, is \(\Tr(M K_\xi(A,B))\).

Denote its supremum by \(\omega^*(M)\) for arbitrary finite auxiliary
spaces, by \(\omega_{\me}^*(M)\) for a maximally entangled pair
\(\Phi_d=d^{-1/2}\sum_{i=1}^d\ket{i,i}\) of arbitrary finite size,
and by \(\omega(M)\) for \(d=1\). A sign flip permits absolute
values. We use \(\omega^*_{\me}\) for the quantity denoted
\(\omega^{\me}\) in \cite[Definition 4.15]{RV}. The commuting bias
\(\omega_{\qc}^*\) uses a common Hilbert space and commuting entries,
as specified in Section~\ref{sec:embedding}.

For a finite matrix list \(a=(a_i)\) write
\[
 \rowg(a)=\sum_i a_i a_i^*,\qquad \colg(a)=\sum_i a_i^*a_i .
\]
Each relaxation of \cite[Definitions 4.8 and 4.18]{RV} takes the
supremum of \(|\Tr(MK)|\) over tensors subject to the following bounds.
All tensor expansions are bilinear over \(\C\).
\begin{itemize}
\item For \(\omega_{\nc}\) require a single expansion
\begin{equation}\label{eq:nc}
 K=\sum_i a_i\otimes b_i,\qquad
 \rowg(a),\colg(a),\rowg(b),\colg(b)\le I .
\end{equation}
\item For \(\omega_{\os}\) require two expansions of the same tensor
\begin{equation}\label{eq:os}
 K=\sum_i a_i\otimes b_i=\sum_j c_j\otimes f_j,\qquad
 \colg(a),\rowg(b),\rowg(c),\colg(f)\le I .
\end{equation}
\end{itemize}
Here and below simultaneous inequalities use the identity on each
relevant space. In \eqref{eq:os} equality is imposed before taking
the trace against \(M\). Multiplying the block row \((a_i\otimes I)_i\)
by the block column \((I\otimes b_i)_i\) gives
\begin{equation}\label{eq:rowcol}
 \left\|\sum_i a_i\otimes b_i\right\|
 \le \|\rowg(a)\|^{1/2}\|\colg(b)\|^{1/2}.
\end{equation}
Interchanging the two sides gives the complementary estimate.
In particular every feasible \(K\) is a contraction and both
relaxations are bounded by \(\|M\|_1\).

\subsection{Results}
Regev and Vidick ask about three near-one comparisons on
\cite[pp.~7--8]{RV}. Theorems~\ref{thm:A} and \ref{thm:B} give
dimension-independent moduli for all three. Throughout, \(C,c>0\)
denote absolute constants that may change between occurrences.
Put \(L_\eps=\log(2/\eps)\) for \(0<\eps\le 1/2\), using natural
logarithms.

\begin{mainthm}[Entangled rounding]\label{thm:A}
For every Hermitian \(M\) with \(\|M\|_1\le1\),
\begin{align*}
 \omega_{\nc}(M)\ge1-\eps
 &\quad\Longrightarrow\quad \omega_{\me}^*(M)\ge1-C\eps L_\eps,\\
 \omega_{\os}(M)\ge1-\eps
 &\quad\Longrightarrow\quad \omega^*(M)\ge1-C\eps L_\eps .
\end{align*}
Moreover \(\omega_{\qc}^*(M)\le\omega_{\os}(M)\).
At \(\eps=0\) the corresponding suprema equal one.
\end{mainthm}

\begin{mainthm}[Unentangled rounding]\label{thm:B}
For the same matrices,
\[
 \omega_{\nc}(M)\ge1-\eps
 \quad\Longrightarrow\quad
 \omega(M)\ge1-C L_\eps^{-1/7}.
\]
The same conclusion holds under \(\omega_{\me}^*(M)\ge1-\eps\).
If either premise holds with \(\eps=0\), a pair of unentangled
observables attains bias one.
\end{mainthm}

Now allow any nonempty affine set \(F_j\subseteq\F_2^2\) of winning
pairs, with possibly entangled questions. Write \(p_{\qc},p^*,p_{\me},p\)
for the suprema of \emph{success probability} in commuting, finite
entangled, maximally entangled and unentangled play, respectively.

\begin{mainthm}[Binary affine tests]\label{thm:C}
For every finite ensemble as above,
\begin{align*}
 p_{\qc}\ge1-\eps &\quad\Longrightarrow\quad
                  p^*\ge1-C\sqrt{\eps L_\eps},\\
 p_{\me}\ge1-\eps &\quad\Longrightarrow\quad
                  p\ge1-C L_\eps^{-1/7}.
\end{align*}
At zero error we get \(p^*=1\) in supremum and \(p=1\) with attainment, respectively.
\end{mainthm}

The difference between a supremum and a maximum is essential.
For the quantum XOR game \(T_2\), Cleve, Liu and Paulsen
\cite[Theorems 5.1 and 5.2]{CLP} give a perfect commuting strategy
and exclude perfect tensor-product play. In Section~\ref{sec:harris}
we examine the separate question of perfect play in the closure of
finite-dimensional correlations.

\subsection{Sharpness for entangled play}
For \(r\in\{\nc,\os\}\) and a physical bias \(p\), put
\begin{equation}\label{eq:modulus}
 D_{r,p}(\eps)=
 \sup\{1-p(M):M=M^*,\ \|M\|_1\le1,\ \omega_r(M)\ge1-\eps\},
\end{equation}
where the question dimensions range over all finite values.
Allowing commuting operators in the converse gives one example
for all the entangled comparisons at once.

\begin{mainthm}[Sharp converse]\label{thm:D}
For every sufficiently small \(\eps>0\) there is a finite quantum
XOR game with \(\|M\|_1=1\) and
\begin{equation}\label{eq:example}
 \omega_{\nc}(M)\ge1-\eps,\qquad
 \omega_{\qc}^*(M)\le1-c\eps\log(1/\eps).
\end{equation}
Consequently \(D_{r,p}(\eps)\asymp\eps\log(1/\eps)\) as
\(\eps\downarrow0\) for all five choices
\[
 \begin{array}{c|c}
 r & p\\ \hline
 \nc & \omega_{\me}^*,\ \omega^*,\ \omega_{\qc}^*\\
 \os & \omega^*,\ \omega_{\qc}^*
 \end{array}
\]
with absolute comparison constants.
\end{mainthm}

Indeed, using the same expansion twice in \eqref{eq:os} gives
\(\omega_{\nc}\le\omega_{\os}\), and inclusion of strategies gives
\(\omega_{\me}^*\le\omega^*\le\omega_{\qc}^*\). Thus
\eqref{eq:example} gives all five lower bounds, while
Theorem~\ref{thm:A} gives the upper bounds. In particular none
of the five moduli is \(O(\eps)\). No lower bound on a difference
of two physical biases follows. The omitted pair
\((\os,\omega_{\me}^*)\) fails even at the endpoint. For \(n>1\),
\(T_n\) has \(\omega_{\os}=1\) and
\(\omega_{\me}^*\le\omega_{\nc}=1/\sqrt n\) by
Theorem~\ref{thm:A} and Lemma~\ref{lem:embed}.

\subsection{Proof outline and relation to earlier rounding}
The global estimates of Regev and Vidick
\cite[Theorems 4.11 and 4.19]{RV} include
\(\omega_{\nc}\le2\sqrt2\,\omega\) and
\(\omega_{\os}\le2\omega^*\). Naor, Regev and Vidick
\cite[Theorem 1.4]{NRV} round a near-optimal complex semidefinite
solution efficiently with expected absolute objective at least
\((1/2-\delta)\) times their semidefinite optimum for input
accuracy \(\delta\). A fixed factor leaves a positive loss at one.

We instead write the game trace as a transition between two vectors
with an inaccessible reference. This formulation is related to
coherent state exchange \cite{LTW} and to the rank-one referee tests
of \cite{CJPP}. See also \cite[Section 5]{RV}. We round an
individual transition by a finite group construction. In the limit,
the mixed moments of the local signs give a scalar function of one
Hermitian contraction. Its deficit at one can be estimated from
its series coefficients. To pass from \eqref{eq:os} to
\eqref{eq:nc} we use rational shifts between maximally entangled
states of different ranks. This is a version of the weighted
amplification in \cite[Theorem 1]{RVG}, which uses the embezzlement
states of van Dam and Hayden \cite{vDH}.

The logarithm in this rounding estimate comes from a sum over
polynomial degrees. To show that every strategy must incur such a
loss on some game, we give the players correlated Gaussian matrices
through finite labels and a pair of quantum registers
(Section~\ref{sec:gaussian}). With \(N=\lceil3/\eps\rceil\),
the correlation weights degree \(j\) in the Hermite expansion
by \(\ee^{-j/N}\). Independent rotations
of two bases force the low-degree terms to lie in the span of odd
matrix words at each sample. In Section~\ref{sec:extraction} we
pass from a single sample in each dimension to two contractions on
a space of words. Their coefficients may still act on a common
infinite-dimensional space.

The key estimate is Proposition~\ref{prop:length}. Appending one
letter to words misses the empty word. For an odd contraction nearly
agreeing with a commuting right action, this defect forces a
fixed positive cost per dyadic scale. Summation gives the factor
\(\log N\). We use the second
player's coefficients twice, first to control a product on a single
vector and then to justify a cancellation that would follow from
cyclicity for a trace. Section~\ref{sec:conclusion} completes the
converse and gives a second derivation for finite entanglement.

The proof without shared entanglement works on the original question
spaces. A Gaussian combination of the input matrices may have a
large kernel, even in an exact agreement problem. We construct perturbations where
two current contractions still have a deficit. The perturbations are
made from words of odd parity, a restriction that keeps the reference
sign out of the players' operations. Finally, two dummy questions
allow a common XOR test to encode the affine equations. A shared
choice of angle removes the dummy observables.

\section{Strategies and transitions}\label{sec:embedding}

A binary measurement with effects \(E_+,E_-\) has signed observable
\(A=E_+-E_-\), a Hermitian contraction with
\(E_\pm=(I\pm A)/2\). In finite dimensions it is a convex combination
of observables. Indeed, in an eigenbasis replace each eigenvalue
\(x\) independently by a sign with mean \(x\). Since every score is
affine in either player's measurement separately, independent
decompositions leave at least one pair with at least the original
score. This also works separately on prescribed diagonal blocks.
Local mixed ancillas can be absorbed into measurements, and a finite
shared mixed state can be purified on one side for unrestricted
entangled play.

In the commuting model, the two matrices \(A=(A_{ij})\) and
\(B=(B_{rs})\), indexed in the respective question bases, have entries
on a common Hilbert space \(\HH\), possibly infinite-dimensional.
The two families of entries commute across sides, including adjoints.
Use a unit vector \(\Omega\in\HH\). The joint probabilities are
computed by products of the two effects on the question state
tensored with \(\ket{\Omega}\bra{\Omega}\). The bias tensor has entries
\begin{equation}\label{eq:commuting}
 K_{ir,js}=\ip{\Omega}{A_{ij} B_{rs}\Omega}.
\end{equation}
For Hermitian contractions, adjoints of entries are already in the
same family. We may dilate each matrix to an observable using
\[
 \begin{pmatrix}A&\sqrt{I-A^2}\\ \sqrt{I-A^2}&-A\end{pmatrix}.
\]
Its square is \(I\), and its first diagonal block is \(A\).
The two extra two-dimensional registers are separate and initialized
in their first basis vectors. Polynomial approximation of the square
root shows that the new entries still commute across parties.
Compressing the two registers recovers both marginals and all joint
probabilities.

\begin{lemma}\label{lem:embed}
A maximally entangled strategy gives a tensor feasible in
\eqref{eq:nc}. Every tensor \eqref{eq:commuting} of commuting
observables is feasible in \eqref{eq:os}. The latter conclusion also
holds for unitary matrices with commuting entries across sides.
\end{lemma}

\begin{proof}
For the first assertion write \(A=(A_{kl})\), \(B=(B_{kl})\) in
\emph{auxiliary} blocks, now with entries acting on the questions.
Expansion in \(\Phi_d\) gives \(d^{-1}\sum_{k,l} A_{kl}\otimes B_{kl}\).
Both Grams of \((A_{kl}/\sqrt d)_{kl}\) equal \(I\), by summing the
diagonal blocks of \(AA^*\) and \(A^*A\) and dividing by \(d\).
The same calculation applies to \(B\).

Return to the question indices in \eqref{eq:commuting}. Choose an
orthonormal basis \((e_l)\) of the finite span of all entries of
\(A,B\) and their adjoints applied to \(\Omega\). Set
\[
 (c_l)_{ij}=\ip{\Omega}{A_{ij}e_l},\qquad
 (f_l)_{rs}=\ip{e_l}{B_{rs}\Omega}.
\]
Insertion of this basis gives \(K=\sum_l c_l\otimes f_l\), with
\begin{align*}
 \rowg(c)_{ii'}&=\sum_j\ip{\Omega}{A_{ij}A_{i'j}^*\Omega}
                 =\delta_{ii'},\\
 \colg(f)_{ss'}&=\sum_r\ip{\Omega}{B_{rs}^* B_{rs'}\Omega}
                 =\delta_{ss'} .
\end{align*}
Commute the entries before insertion and put
\[
 (a_l)_{ij}=\ip{e_l}{A_{ij}\Omega},\qquad
 (b_l)_{rs}=\ip{\Omega}{B_{rs}e_l}.
\]
Then \(K=\sum_l a_l\otimes b_l\). The two other Grams have entries
\(\sum_i\ip{\Omega}{A_{ij}^* A_{ij'}\Omega}=\delta_{jj'}\) and
\(\sum_s\ip{\Omega}{B_{rs}B_{r's}^*\Omega}=\delta_{rr'}\).
Only unitarity and cross commutation were used.
\end{proof}

\subsection{A signed purification}\label{sec:purify}
Suppose \(s=\|M\|_1>0\). In an orthonormal spectral decomposition
\(M=\sum_j\lambda_j\ket{v_j}\bra{v_j}\), omit the zero eigenvalues.
On a reference with basis \(\ket j\) put
\begin{equation}\label{eq:purify}
 \psi=\sum_j\sqrt{|\lambda_j|/s}\ v_j\otimes\ket j,\qquad
 J\ket j=\sgn(\lambda_j)\ket j,\qquad \phi=J\psi .
\end{equation}
Both vectors have norm one. Orthogonality of the reference basis gives
\begin{equation}\label{eq:transition}
 s\ip{\phi}{K\psi}=\Tr(MK).
\end{equation}
For any auxiliary vector \(\xi\) the same formula replaces \(K\)
on the right by \(K_\xi(V,W)\) and the inner product on the left by
\(\ip{\phi\otimes\xi}{(V\otimes W)(\psi\otimes\xi)}\).
The reference is untouched throughout.

We will obtain contractions \(V,W\) that need not be Hermitian.
Introduce an extra shared pair \(\Phi_2\) and on the respective
halves use the Hermitian contractions
\begin{equation}\label{eq:corners}
 \begin{pmatrix}0&V^*\\ V&0\end{pmatrix},\qquad
 \begin{pmatrix}0&W^*\\ W&0\end{pmatrix}.
\end{equation}
Compression in this pair averages \(K_\xi(V,W)\) and its adjoint.
Since \(M=M^*\), the bias is \(\Real\Tr(MK_\xi(V,W))\).
Choosing observable extrema as above preserves at least this bias.
When \(\xi\) is maximally entangled so is \(\xi\otimes\Phi_2\).

\section{Sign rounding from finite groups}\label{sec:sign}

The free-group Chebyshev sign-rounding lemma below is shared with
the author's companion manuscript on log-free quantum interactive
compression and direct sum \cite{QCOMP-DS}. We give the full argument
here, including the order of the two matrix products.

\begin{lemma}[Rounding a transition]\label{lem:transition}
Let \(K=\sum_i a_i\otimes b_i\) satisfy all four bounds in
\eqref{eq:nc}, allowing rectangular local maps. Let \(\psi,\phi\)
be unit vectors on the input and output spaces with a common
reference, and put \(u=1-\Real\ip{\phi}{K\psi}\). For every
\(\delta>0\) there are local unitaries on padded spaces and a finite
maximally entangled pair \(\Phi\) such that
\begin{equation}\label{eq:distance}
 \norm{(U\otimes V)(\ket{00}\psi\otimes\Phi)
                     -\ket{11}\phi\otimes\Phi}^2
 \le C h(u)+\delta,\qquad
 h(t)=t\log(2\ee/t),\quad h(0)=0 .
\end{equation}
The two bits are local registers. All other padding is by isometric
inclusion. No unitary acts on the reference.
\end{lemma}

\subsection{Completion and the two tags}
Pad each list with zeros to square local maps, using fixed embeddings
of its input and output. The deficits \(I-\rowg(a)\) and
\(I-\colg(a)\) are positive with a common trace \(q\). For \(q>0\)
write their respective eigenvalues and orthonormal eigenvectors as
\(r_k,e_k\) and \(c_l,f_l\). Append the maps
\(\sqrt{r_k c_l/q}\ket{e_k}\bra{f_l}\), paired with zero on the other
side. Their row Gram is \(\sum_k r_k\ket{e_k}\bra{e_k}\) and their
column Gram is \(\sum_l c_l\ket{f_l}\bra{f_l}\). If \(q=0\) both
deficits vanish. Complete the other side on disjoint new indices.
This preserves \(K\) and gives four identities.

On adding the two tags form
\[
 A_i=\begin{pmatrix}0&a_i^*\\a_i&0\end{pmatrix},\qquad
 B_i=\begin{pmatrix}0&b_i^*\\b_i&0\end{pmatrix},\qquad
 D=\sum_i A_i\otimes B_i .
\]
Then \(\sum_i A_i^2=\sum_i B_i^2=I\), and \(D\) is a Hermitian
contraction by \eqref{eq:rowcol}. On the subspace with matching tags
\(00,11\) it acts as
\begin{equation}\label{eq:tags}
 \begin{pmatrix}0&K^*\\K&0\end{pmatrix},\qquad
 v=2^{-1/2}(\ket{00}\psi+\ket{11}\phi),\qquad
 \ip v{Dv}=1-u .
\end{equation}

\subsection{A finite model for free involutions}
For now take any fixed Hermitian families \(A_i,B_i\) with the two
square sums equal to \(I\). For \(d\) replicates use letters
\(\alpha=(i,l)\), \(1\le l\le d\), and write \(i(\alpha)=i\).
The words are those of the free product of copies of
\(\mathbb Z/2\mathbb Z\), with adjacent equal letters cancelling.
For an integer cutoff \(N\) take the finite set of reduced words of
length at most \(N\), including the empty word. A letter acts by
prepending itself and reducing if the result stays in the set. It
fixes the remaining boundary words. This pairs the nonfixed words
in transpositions. A nonempty reduced word of length at most \(N\)
moves the empty word, since each successive suffix stays in the set.
In the finite group generated by these permutations, pass to the
left regular representation and denote its generators by \(G_\alpha\).
They are real symmetric permutation matrices. A nonidentity element
acts without fixed points in this representation. Consequently for
length at most \(N\) the normalized trace \(\tau\) of any word is
one if it reduces to the empty word and zero otherwise.

Form
\begin{equation}\label{eq:xy}
 X=d^{-1/2}\sum_\alpha A_{i(\alpha)}\otimes G_\alpha,\qquad
 Y=d^{-1/2}\sum_\alpha B_{i(\alpha)}\otimes G_\alpha .
\end{equation}
Write \(\bell(R,S)=K_\Phi(R,S)\) for compression in the maximally
entangled pair on the two copies of the regular representation.
Let
\[
 p_0=1,\qquad p_1=x,\qquad p_{k+1}=xp_k-p_{k-1}\quad(k\ge1).
\]

\begin{lemma}[Mixed Chebyshev moments]\label{lem:moments}
For each fixed \(a,b\ge0\), as \(d,N\to\infty\),
\begin{equation}\label{eq:cheb}
 \bell(p_a(X),p_b(Y))\ \longrightarrow\
 \mathbf 1_{\{a=b\}} D^a
\end{equation}
in operator norm on the fixed data spaces.
\end{lemma}

\begin{proof}
For a word \(\alpha=\alpha_1\cdots\alpha_k\) abbreviate the data
product in the indicated order by \(A_\alpha\) and the auxiliary
product by \(G_\alpha\), and use the analogous notation for Bob.
The term of \(\bell(X^k,Y^l)\) from words \(\alpha,\gamma\) is
\begin{equation}\label{eq:ordered}
 d^{-(k+l)/2}(A_\alpha\otimes B_\gamma)
              \tau(G_{\alpha_1}\cdots G_{\alpha_k}
                    G_{\gamma_l}\cdots G_{\gamma_1}).
\end{equation}
Indeed, on the auxiliary space expansion in its basis gives
\(\ip{\Phi}{(R\otimes S)\Phi}=\tau(R S^{\tp})\). Only the auxiliary
word is transposed. In particular the data product \(B_\gamma\)
retains its order and its complex entries. For \(N\ge k+l\), the
trace tests equality of the two separately reduced words.

Odd total degree gives zero. At degree \(2h=k+l\), a contributing
word has at most \(h\) distinct letters. For \(h>0\), patterns with
fewer have \(O(d^{h-1})\) labelings, since the number of data indices
and the degrees are fixed. Each coefficient product has norm at most
one, so their normalized contribution is \(O(d^{-1})\). In a leading
pattern each letter occurs twice. The two occurrences are paired
without crossings in the order of the trace. Indeed adjacent
cancellation removes an innermost pair, and reversing the successive
removals produces a noncrossing pairing. Conversely such a pairing
cancels from the inside. Different pairs use distinct letters. For
a fixed assignment of data indices to pairs, with \(m_i\) pairs of
index \(i\), the number of replicate assignments is
\[
 \prod_i (d)_{m_i}=d^h+O(d^{h-1}),\qquad
 (d)_m=d(d-1)\cdots(d-m+1).
\]
Hence in the limit each pair index is summed independently.

A pair internal to one half encloses only internal pairs there.
Successively summing innermost pairs inserts \(\sum_i A_i^2=I\)
or \(\sum_i B_i^2=I\). If \(r\) pairs cross from one half to the
other, their indices occur in the same order in the two original
data words because the second auxiliary half was reversed.
Their sum is
\[
 \sum_{i_1,\ldots,i_r} A_{i_1}\cdots A_{i_r}
           \otimes B_{i_1}\cdots B_{i_r}=D^r .
\]
Let \(b_{kr}\) count nonnegative walks of \(k\) steps of size
\(\pm1\) from zero to \(r\). Reading either original half from its
outer end, an up step opens a pair and a down step closes the last
unclosed pair. There are \(r\) openings left, joined uniquely to
the other half in noncrossing order. Thus the power limit is
\(\sum_r b_{kr}b_{lr}D^r\), also for degree zero. Multiplication by
\(x\) on the \(p_r\) basis has this walk recurrence, including
\(xp_0=p_1\). Hence \(x^k=\sum_r b_{kr}p_r(x)\). The change of basis
is triangular with diagonal one. Inverting it in each argument gives
\eqref{eq:cheb}.
\end{proof}

\subsection{A check in degrees two and three}
For an order-sensitive example let \(A_i=B_i=\sigma_i/\sqrt3\) with
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0&-\ii\\\ii&0\end{pmatrix},\qquad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Distinct matrices anticommute and \(\sigma_2^\tp=-\sigma_2\).
Put \(n=3d\), \(C_\alpha=\sigma_{i(\alpha)}/\sqrt n\) and
\(P_\alpha=C_\alpha\otimes C_\alpha\). Direct action on the four
basis vectors gives
\(\sum_\alpha P_\alpha=D=(2F-I)/3\), where \(F\) exchanges the two
qubits. We have \(C_\alpha^2=I/n\) and
\(\sum_\alpha P_\alpha^2=I/n\).

Take \(N\ge6\). Distinct reduced words of length at most three
are orthogonal under the trace test in \eqref{eq:ordered}.
In \(p_2(X)=X^2-I\) only words \(\alpha\gamma\) with
\(\alpha\ne\gamma\) remain. The matching coefficient on Bob's side
is \(C_\alpha C_\gamma\). Hence
\[
 \bell(p_2(X),p_2(Y))=\sum_{\alpha\ne\gamma}P_\alpha P_\gamma
                     =D^2-I/n .
\]
In \(X^3\) the terms with the first two letters equal sum to \(X\).
So do those with the last two letters equal. Their intersection
contributes \(X/n\).
Thus \(p_3(X)=X^3-2X\) consists of the reduced length-three sum
and \(-X/n\). The first and third letters of a reduced word may
agree. Inclusion and exclusion give
\begin{align*}
 \bell(p_3(X),p_3(Y))
 &=\sum_{\substack{\alpha\ne\gamma\\\gamma\ne\lambda}}
      P_\alpha P_\gamma P_\lambda+D/n^2\\
 &=D^3-2D/n+2D/n^2 .
\end{align*}
The mixed degrees \(2,3\) give zero by parity. The diagonal limits
are \((5I-4F)/9\) and \((14F-13I)/27\). Reversing Bob's data product
would instead give \(((D^\Gamma)^k)^\Gamma\) in degree \(k\), with
\(\Gamma\) the partial transpose on Bob. Since
\(F^\Gamma=2\ket{\Phi_2}\bra{\Phi_2}\), these would be
\((I+4F)/9\) and \((14F-I)/27\), respectively.

\subsection{From polynomials to signs}
Let \(\nu\) be the probability measure on \([-2,2]\) with density
\(\sqrt{4-x^2}/(2\pi)\). The substitution \(x=2\cos\theta\) gives
\[
 p_k(2\cos\theta)=\frac{\sin((k+1)\theta)}{\sin\theta},\qquad
 \dd\nu=\frac2\pi\sin^2\theta\dd\theta\quad(0\le\theta\le\pi)
\]
extended continuously at \(\theta=0,\pi\), with the integration limits
put in increasing order. Thus the \(p_k\)
are orthonormal, and complete by polynomial density. Take
\(\sgn(0)=1\).

\begin{lemma}\label{lem:sign}
In the setting of Lemma~\ref{lem:moments},
\begin{equation}\label{eq:g}
 \bell(\sgn X,\sgn Y)\ \longrightarrow\
 g(D),\qquad
 g(x)=\sum_{k\ {\rm odd}}\alpha_k x^k,\qquad
 \alpha_k=\left|\int \sgn(t)p_k(t)\dd\nu(t)\right|^2 .
\end{equation}
On \([-1,1]\) we have \(0\le1-g(x)\le C h(1-x)\).
\end{lemma}

\begin{proof}
For a fixed unit data vector, the marginal spectral law of \(X\) is
obtained by evaluating a function of \(X\) in that vector and taking
normalized trace on the auxiliary factor. Equation~\eqref{eq:cheb}
with \(b=0\) gives convergence of every polynomial integral to its
\(\nu\)-integral. This also holds for \(Y\). To justify the passage
through the sign discontinuity, let \(\mu\) denote one of these
varying laws. For any \(R>2\), fixed \(j\ge0\) and \(2m>j\),
\[
 \limsup_{d,N\to\infty}\int_{|x|>R}|x|^j\dd\mu
 \le R^{j-2m}\int x^{2m}\dd\nu\le R^j(2/R)^{2m}.
\]
Letting \(m\) increase removes the tails, including those of any
fixed polynomial. Uniform polynomial approximation on \([-R,R]\)
now gives convergence for bounded continuous functions. Approximate
\(\sgn\) by a continuous interpolation on \([-\zeta,\zeta]\);
a continuous majorant of that interval supported in
\([-2\zeta,2\zeta]\) bounds its limiting mass by
\(\nu([-2\zeta,2\zeta])\). This tends to zero. Together with the tail
estimate this proves convergence for \(|\sgn-P|^2\) for every fixed
real polynomial \(P\). Polarization on a fixed finite basis gives
the corresponding operator norm convergence of the compressed
marginals to scalar matrices.

For any \(R,S\) on the local systems, Cauchy--Schwarz between two
unit data vectors tensored with \(\Phi\) yields
\[
 \|\bell(R,S)\|
 \le \|\bell(RR^*,I)\|^{1/2}\|\bell(I,S^*S)\|^{1/2}.
\]
Replace the first sign by \(P(X)\), then the second by \(P(Y)\).
The limsup of the total norm error is at most
\((1+\|P\|_{L^2(\nu)})\|\sgn-P\|_{L^2(\nu)}\). Take \(P\) to be
successive orthogonal projections of sign onto the polynomial
spaces. By \eqref{eq:cheb} their mixed limits are the partial sums
in \eqref{eq:g}. Even coefficients vanish by symmetry, and Parseval
gives \(\sum_k\alpha_k=1\). Hence the series converges in operator
norm, with no assumption on the largest finite eigenvalues of \(X,Y\).

Before squaring, the coefficient is
\[
 \frac2\pi\int_0^\pi
    \sgn(\cos\theta)\sin((k+1)\theta)\sin\theta\dd\theta .
\]
Integration by parts on each half interval bounds its absolute value
by \(C/(k+1)\), since both the boundary terms and the integral of
\(|\cos\theta|\) have bounded numerators. For \(t=1-x\) use
\(0\le1-x^k\le\min(2,kt)\). When \(0<t<1\),
\[
 1-g(x)\le C t\sum_{1\le k\le 1/t}\frac1k
              +C\sum_{k>1/t}\frac1{k^2}
          \le C t\log(2\ee/t).
\]
At \(t=0\) the deficit is zero, and for \(1\le t\le2\) use
\(1-g(x)\le2\) and \(h(t)\ge1\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:transition}]
The function \(h\) is increasing and concave on \([0,2]\), since
\(h'(t)=\log(2/t)\) and \(h''(t)=-1/t\) in the interior. Apply
Lemma~\ref{lem:sign} and Jensen's inequality in the spectral measure
of \(D\) at \(v\) in \eqref{eq:tags}. This gives
\[
 1-\ip v{g(D)v}\le C h(1-\ip v{Dv})=C h(u).
\]
On the matching tags every odd power of \(D\) has zero diagonal
blocks. Thus \(\ip v{g(D)v}\) is the real part of the \(00\) to \(11\)
matrix element between the prescribed endpoints. Norm convergence
in \eqref{eq:g} also holds after adjoining the identity on the
reference. Consequently for large finite \(d,N\), the same real
transition for \(U=\sgn X,V=\sgn Y\) is at least
\(1-C h(u)-\delta/2\). The two signs are unitaries, so the squared
distance is twice the transition deficit. This proves
\eqref{eq:distance} after changing \(C\). Only the estimate uses
the superposition \(v\). The initial tags are the fixed product
\(\ket{00}\), including when \(u=0\).
\end{proof}

\section{Removing the weights and proving Theorem A}\label{sec:levels}

Regev and Vidick use a generalized singular value decomposition
to obtain proportional lists \cite[Claim 6.5 and pp.~38--39]{RV}.
We give the reduction for the four separate bounds by first
removing redundant columns.

\begin{lemma}\label{lem:weights}
A nonzero tensor satisfying \eqref{eq:os} admits a representation
\(K=\sum_i a_i\otimes b_i\) and positive numbers \(s_i\) with
\begin{equation}\label{eq:weights}
 \colg(a),\rowg(b)\le I,\qquad
 \sum_i s_i^2 a_i a_i^*\le I,\qquad
 \sum_i s_i^{-2} b_i^* b_i\le I .
\end{equation}
\end{lemma}

\begin{proof}
Vectorize the matrices in each list as columns of \(A,B\), so the
flattening of \(K\) is \(A B^\tp\). A unitary change of list indices
\((A,B)\mapsto(AU,B\overline U)\) preserves the flattening because
\(U\overline U^\tp=I\). Expanding a Gram after this change sums
the products \(U_{ij}\overline U_{kj}\) over \(j\), giving
\(\delta_{ik}\), and likewise for each of the four Grams.
Choose the last columns of \(U\) to span the kernel of \(A\) and
discard the zero pairs. Discarding terms decreases the Grams in
the positive order. Now make the corresponding change on the
second list to remove its kernel. The retained columns on the first
side remain independent since a unitary change of an independent
list and passage to a sublist preserve independence.

Apply this procedure separately to the two expansions. In each,
both lists have full column rank, so the number of columns equals
the rank of the flattening. The column space of \(A\) is the range
of \(A B^\tp\), since \(B^\tp\) is onto. Therefore the second pair
of lists is \(AS,BS^{-\tp}\) for some invertible scalar matrix
\(S\), the second identity following by cancelling \(A\).
Write \(S=U\Sigma V^*\) with \(\Sigma=\diag(s_i)>0\). Then
\(S^{-\tp}=\overline U\Sigma^{-1}V^\tp\). Mix the first pair by
\(U,\overline U\) and the second by \(V,\overline V\). In these
coordinates the second lists are \(s_i a_i,s_i^{-1}b_i\) for the
first lists \(a_i,b_i\). This gives \eqref{eq:weights}.
\end{proof}

The four Gram bounds in \eqref{eq:weights} are the input bounds in
\cite[Theorem 1]{RVG} with \(x_i=s_i a_i,\ y_i=s_i^{-1}b_i\)
and \(t_i=s_i^{-1}\). For the transition argument we give a direct
construction with a common scalar overlap on the full tensor.

\begin{lemma}[Rational levels]\label{lem:levels}
Given \eqref{eq:weights}, for any \(\lambda>0\) and integer \(H\ge1\)
there are finite auxiliary spaces with shared unit vector \(\chi\)
and an enlarged tensor \(\widetilde K\) satisfying \eqref{eq:nc}
such that
\begin{equation}\label{eq:leveloverlap}
 (I\otimes\bra{\chi})\widetilde K(I\otimes\ket{\chi})
     =\ee^{-\lambda}\frac{H}{H+1}K .
\end{equation}
\end{lemma}

\begin{proof}
By density of the positive rationals choose integers \(m_i,n_i>0\) with
\[
 \ee^{-\lambda}s_i^{-2}\le m_i/n_i\le\ee^\lambda s_i^{-2}.
\]
First fix one index and suppress it, writing \(m,n\). Both players use a copy of
\[
 \K=\bigoplus_{l=0}^H\K_l,\qquad
 \dim\K_l=m^l n^{H-l}.
\]
Give these spaces fixed ordered bases. For the step \(l\to l+1\)
identify the bases with \(n\) and \(m\) copies, respectively, of
the same set of size \(q_l=m^l n^{H-l-1}\). For \(1\le u\le m\),
\(1\le v\le n\), define \(J_{uv}\) by summing over all steps the
maps
\[
 \ket{v,r}_l\longmapsto\ket{u,r}_{l+1},\qquad 1\le r\le q_l,
\]
zero on other input blocks for that step. The domains of distinct
steps are orthogonal, as are their ranges. For the projections onto
the levels below the top and above the bottom this gives
\begin{equation}\label{eq:shiftgram}
 \sum_{u,v} J_{uv}^*J_{uv}=m\Pi_{<H},\qquad
 \sum_{u,v} J_{uv}J_{uv}^*=n\Pi_{>0}.
\end{equation}
Let \(\Phi^{(l)}\) be the maximally entangled vector on the two
copies of level \(l\) in their common basis. The operator
\(R=\sum_{u,v}J_{uv}\otimes J_{uv}/\sqrt{mn}\) sends
\(\Phi^{(l)}\) to \(\Phi^{(l+1)}\) for \(l<H\). Indeed, each output
pair with label \((u,r)\) receives amplitude
\(n/\sqrt{nq_l\,mn}=1/\sqrt{mq_l}\). It kills the top level.
Consequently
\[
 \chi_i=\frac1{\sqrt{H+1}}\sum_{l=0}^H\Phi^{(l)}
 \quad\text{satisfies}\quad \ip{\chi_i}{R\chi_i}=\frac{H}{H+1}.
\]

Use a separate such pair of spaces for each \(i\), take
\(\chi=\bigotimes_i\chi_i\), and let \(J_{uv}^{(i)}\) act only on
the \(i\)-th local space. On index \((i,u,v)\) use the paired maps
\[
 \widetilde a_{iuv}=\ee^{-\lambda/2}a_i\otimes J_{uv}^{(i)}/\sqrt{m_i},
 \qquad
 \widetilde b_{iuv}=\ee^{-\lambda/2}b_i\otimes J_{uv}^{(i)}/\sqrt{n_i}.
\]
By \eqref{eq:shiftgram} the first column Gram and second row Gram
are bounded by the original unweighted ones tensored with identity.
In the first row Gram the multiplier is
\(\ee^{-\lambda}n_i/m_i\le s_i^2\), and in the second column Gram
it is \(\ee^{-\lambda}m_i/n_i\le s_i^{-2}\), after bounding the
projections by identity. This proves all four bounds for the tensor
of the new lists. Its compression in \(\chi\) gives
\eqref{eq:leveloverlap}, since each summand acts on just one pair
of level spaces and the overlap factor is independent of \(i\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The commuting assertion follows from Lemma~\ref{lem:embed}.
For either relaxation take a feasible \(K\) with
\(t=\Real\Tr(MK)\ge1-\eps-\delta>0\) for small \(\delta>0\),
multiplying one side of each expansion by the same phase if needed.
Then \(1\ge s=\|M\|_1\ge t\). With the vectors of
\eqref{eq:purify} the real transition is \(t/s\).

For \(\omega_{\nc}\) keep \(K\) and take \(\chi\) trivial.
For \(\omega_{\os}\) apply Lemmas~\ref{lem:weights} and
\ref{lem:levels}, choosing \(\lambda\) small and \(H\) large so
that \(\ee^{-\lambda}H/(H+1)\ge1-\delta\). Use the same \(\chi\)
at both endpoints of the transition. In both cases we now have
four bounds and real transition at least \((1-\delta)t/s\).
Its deficit \(u\) is at most \(\eps+2\delta\).

Apply Lemma~\ref{lem:transition} with slack \(\delta\).
Compress each local unitary from its initial tag to its terminal
tag, obtaining contractions \(V,W\) acting on the questions and
the shared resources \(\xi=\chi\otimes\Phi\). The real transition
is at least \(1-C h(\eps+2\delta)-\delta\), by the squared distance
identity for unit vectors. By \eqref{eq:transition} this gives
\[
 \Real\Tr(MK_\xi(V,W))\ge s\big(1-C h(\eps+2\delta)-\delta\big).
\]
Use \eqref{eq:corners} and choose observable extrema. In the first
case all shared resources are maximally entangled. In the second,
the level states may have unequal Schmidt coefficients. Taking the
supremum and sending \(\delta\) to zero proves both conclusions,
since \(1-s\le\eps+\delta\) and \(h(\eps)\le C\eps L_\eps\).
Continuity at zero gives the endpoint. The choices of finite groups
and ranks may depend on the full input data and the positive slack.
\end{proof}

\section{A finite game from correlated matrices}\label{sec:gaussian}

We turn to the converse in Theorem~\ref{thm:D}. Fix a large integer
\(N\) and set \(t=\ee^{-1/N}\). We will choose the number \(m\) of
matrices depending on \(N\), then take their common size \(d\)
sufficiently large for this fixed choice. Write \(\tau_d=\Tr/d\).

\subsection{The questions}
Let \(X=(X_1,\ldots,X_m)\) consist of \(d\)-by-\(d\) matrices with
independent entries \((a+\ii b)/\sqrt{2d}\), using independent
standard real Gaussians \(a,b\). Take an independent copy \(X'\) and
set
\[
 Y=tX+\sqrt{1-t^2}\,X'.
\]
Independently draw \(g=(U,V)\) from Haar probability measure on
\(U(d)\times U(d)\), acting by \((gy)_i=Uy_iV^*\).
Choose a common finite measurable partition \(\mathcal P\) of the
space of tuples. Send orthogonal cell labels \([X]\) and \([gY]\)
to Alice and Bob, respectively. Each also receives a tag with basis
\(L,R\) and a \(d\)-dimensional register. With an independent uniform sign
\(s\in\{1,-1\}\), the state on the tags and registers is
\((v_L+s v_R)/\sqrt2\), where
\begin{equation}\label{eq:states}
 \begin{aligned}
 v_L&=d^{-1/2}\sum_a\ket{L,a}\otimes\ket{L,\overline U e_a},\\
 v_R&=d^{-1/2}\sum_b\ket{R,b}\otimes\ket{R,\overline V e_b}.
 \end{aligned}
\end{equation}
Here the bar means entrywise conjugation in the given basis.
The desired product of answers is \(s\). Neither player learns \(g\).

For each label pair and sign of positive probability take the
conditional mean of the density matrix. These finitely many states
with their probabilities define the game \(M\), with
\(\|M\|_1\le1\). All subsequent score calculations can use the
original random draws by linearity. Averaging the signed projector
over \(s\) leaves
\((\ket{v_L}\bra{v_R}+\ket{v_R}\bra{v_L})/2\), conditional on the
other draws.

\begin{lemma}[Four Gram bounds]\label{lem:gramgame}
For every sufficiently large \(N\) one can choose \(m=m(N)\) so
that for all sufficiently large \(d\) some finite partition gives
\begin{equation}\label{eq:relaxed}
 \omega_{\nc}(M)\ge1-3/N.
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 D(x)^2=\max\left\{1,\left\|m^{-1}\sum_i x_i^*x_i\right\|,
                       \left\|m^{-1}\sum_i x_ix_i^*\right\|\right\},
 \qquad A_i(x)=\frac{x_i}{\sqrt m\,D(x)} .
\]
For \(A_i^{\mathcal P}=\E[A_i\mid\mathcal P]\) both Grams are at
most \(I\). Indeed apply conditional Jensen to the squared norm of
each matrix and its adjoint on a fixed vector, then sum in \(i\).
On Alice's cell use the list with tag matrices
\[
 \begin{pmatrix}
 0&A_i^{\mathcal P}\\ (A_i^{\mathcal P})^*&0
 \end{pmatrix}.
\]
On Bob's cell use its entrywise conjugate. Taking direct sums over
the respective labels, both lists are Hermitian with square sums
bounded by \(I\), giving \eqref{eq:nc}. The two surviving transitions
in \eqref{eq:states} give the score
\begin{equation}\label{eq:relpair}
 \Real\E\sum_i\tau_d\big((A_i^{\mathcal P}(X))^*
                    U^*A_i^{\mathcal P}(gY)V\big).
\end{equation}
With the raw list \(x_i/\sqrt m\) on both sides this would be
\(m^{-1}\Real\E\sum_i\tau_d(X_i^*Y_i)=t\).

Use the list norm
\(\|A\|_2^2=\E\sum_i\tau_d(A_i(X)^*A_i(X))\).
For each unit vector \(v\), the random variable
\(m^{-1}\sum_i\|X_i v\|^2\) is the average of \(md\) independent
mean-one exponentials. The moment generating function
\((1-z)^{-1}\) for \(z<1\) gives upper and lower Chernoff rates
\(u-\log(1+u)\) and \(-u-\log(1-u)\). Each is at least \(u^2/4\)
for \(0<u<1\), by differentiation. The same bounds hold for the
adjoints. A maximal \(1/4\)-separated set on the unit sphere is a
\(1/4\)-net of size at most \(9^{2d}\) by packing balls of radius
\(1/8\). A Hermitian quadratic form changes by at most half the
operator norm from a unit vector to its net point. Applied to the
two empirical Grams minus \(I\), these estimates give
\[
 \Pr\{D(X)^2>1+2u\}\le4\exp(2d\log9-mdu^2/4).
\]
Set \(u=1/(10N)\) and choose \(m\) so that
\(mu^2/4>2\log9+1\). On the good event \(1-1/D\le u\). The
squared pointwise norm \(Q=m^{-1}\sum_i\tau_d(X_i^*X_i)\) of the
raw list satisfies \(\E Q=1\) and \(\E Q^2=1+1/(md^2)\) by the
same exponential calculation. Cauchy--Schwarz bounds its integral
on the exceptional event by \(o_d(1)\). Thus the norm cost of
dividing by \(D\) is at most \(u+o_d(1)\).

For each fixed \(d\), simple function approximation followed by
orthogonal projection gives a finite partition with
\(\|A-A^{\mathcal P}\|_2\le u\). The two raw lists have norm one,
the two conditional lists have norm at most one, and \(gY\) has
the same law as \(X\). Replacing the lists one at a time in
\eqref{eq:relpair} therefore costs at most \(4u+o_d(1)\) in total.
Since \(t\ge1-1/N\), this proves \eqref{eq:relaxed}.
\end{proof}

\subsection{Averaging a commuting strategy}
Fix an arbitrary finite partition. Compress the two Hermitian
measurements to the received labels. Denote their \(L,R\) blocks
by \(F_0(X)\) and \(B_0(gY)\), contractions in \(d\)-by-\(d\)
matrices over the two commuting entry algebras on \(\HH\). These
functions are constant on cells. With the shared vector \(\Omega\),
the bias is
\begin{equation}\label{eq:rawscore}
 \Real\E\,\frac1d\sum_{a,b}
 \ip{\Omega}{F_0(X)_{ab}
   [\overline U^{\,*} B_0(gY)\overline V]_{ab}\Omega}.
\end{equation}
Indeed the \(v_R\) to \(v_L\) transition uses the same ordered pair
\(a,b\) in both entries. For example, at \(d=1\) the choice
\(U=\ii,V=1,F_0=1,B_0=-\ii\) gives \(1\) in this expression.

Average Bob's block and define the corresponding average on Alice's
side by
\begin{align*}
 B(y)&=\int\overline U^{\,*} B_0(gy)\overline V\dd g,
 &B(gy)&=\overline U B(y)\overline V^{\,*},\\
 F(x)&=\int U^*F_0(gx)V\dd g,
 &F(gx)&=UF(x)V^* .
\end{align*}
The transformation rules follow by right invariance of Haar measure.
After the first average, the joint law of \(X,Y\) permits replacing
them by \(gX,gY\) for each fixed \(g\). In the bilinear entry sum,
moving the two scalar matrices from \(B(gY)\) to the first factor
gives \(U^*F_0(gX)V\). Integrating again proves that the score is
\begin{equation}\label{eq:twirl}
 \Real\E\,\frac1d\sum_{a,b}\ip{\Omega}{F(X)_{ab}B(Y)_{ab}\Omega}.
\end{equation}
Both averages are contractions. They take values in finite-dimensional
linear spans of the original entries, so integration requires no
separability hypothesis on \(\HH\).

Form the matrices and vector arrays
\[
 A=\begin{pmatrix}0&F\\ F^*&0\end{pmatrix},\qquad
 D_B=\begin{pmatrix}0&B\\ B^*&0\end{pmatrix},\qquad
 f_{ij}=A_{ij}\Omega,\qquad h_{ij}=(D_B)_{ij}^*\Omega .
\]
Here \(i,j\) run over all \(2d\) tag and register indices. The last
adjoint acts on an individual entry, keeping \(i,j\) fixed. Use
the pointwise Hilbert norm and its Gaussian average
\[
 |f|^2=\frac1{2d}\sum_{i,j}\|f_{ij}\|^2,\qquad
 \|f\|^2=\E|f(X)|^2 ,
\]
and likewise for \(h\). Summing diagonal entries of \(A^*A\) and
\(D_B D_B^*\) shows that both pointwise norms are at most one.
The two tag directions give conjugate contributions by commutation
across players. Hence \eqref{eq:twirl} equals
\(\Real\E\ip{h(Y)}{f(X)}\) with the pointwise inner product.

\subsection{The loss at successive Hermite cutoffs}
Write \(f_j,h_j\) for the components of total Hermite degree \(j\)
in the standardized real coordinates and \(f_{\le k}=\sum_{j\le k}f_j\).
The subscript now denotes a degree. Conditioning on \(X\) multiplies
degree \(j\) in \(Y\) by \(t^j\). Indeed the real Gaussian generating
function \(\exp(z\cdot y-\|z\|^2/2)\) averages conditionally to the
one at \(x\) with parameter \(tz\). The expected product of two
generating functions with parameters \(z,w\) is \(\exp(z\cdot w)\),
giving orthogonality by coefficient comparison. Polynomials are
dense since the Laplace transform of the Gaussian measure times an
orthogonal \(L^2\) function is entire with all derivatives zero at
the origin, and the Fourier transform is injective. These facts
apply componentwise to the finite spans above.

Write the score as \(1-s_0\). Expanding the real pairing by degree
gives the exact identity
\begin{equation}\label{eq:hermite}
 \begin{aligned}
 2s_0={}&(1-\|f\|^2)+(1-\|h\|^2)\\
 &+\sum_j(1-t^j)(\|f_j\|^2+\|h_j\|^2)
       +\sum_j t^j\|f_j-h_j\|^2 .
 \end{aligned}
\end{equation}
The last two sums together dominate
\(\tfrac12\sum_j(1+t^j)\|f_j-h_j\|^2\). Also
\(1-t^j\ge(1-\ee^{-1})\min(j/N,1)\). For \(1\le K\le N\)
we conclude that
\begin{align}
 \|f-h\|^2&\le4s_0,\label{eq:agreement}\\
 \sum_{k=0}^{K-1}(1-\|f_{\le k}\|^2)
 &=K(1-\|f\|^2)+\sum_j\min(j,K)\|f_j\|^2
 \le C N s_0 .\label{eq:cuts}
\end{align}
A component of degree \(j\) contributes once at each cutoff below
\(j\). This counting will allow us to keep track of mass lost on
passing to a limit.

\section{From a matrix sample to operators on words}\label{sec:extraction}

The Hermite projections in \eqref{eq:cuts} live in a space whose
dimension grows with \(d\). We first replace each by a projection
onto the span of a fixed list of matrix words evaluated at one
sample. We then let \(d\) grow, with no restriction on the growth
of the players' auxiliary space.

\subsection{Why only odd words occur}
Use the \(p=2m\) Hermitian coordinates
\[
 S_{2i-1}=\frac{X_i+X_i^*}{\sqrt2},\qquad
 S_{2i}=\frac{X_i-X_i^*}{\ii\sqrt2}.
\]
For a sample \(x\) let \(\mathcal O_k(x)\) be the complex span of all
products of odd length at most \(k\) in \(S_1(x),\ldots,S_p(x)\),
using normalized Hilbert--Schmidt inner product
\(\tau_d(R^*S)\). Write \(P_k(x)\) for orthogonal projection onto
this span, acting separately in each tag block and tensored with
the identity on the vector entries. In particular \(P_0=0\).
The projection is measurable by choosing the first independent
sublist of maximal size and inverting its Gram matrix on each rank
stratum.

\begin{lemma}\label{lem:pointwise}
For \(d>2K+2\) and \(0\le k<K\), the polynomial representative of
\(f_{\le k}\) satisfies
\[
 P_k(x)f_{\le k}(x)=f_{\le k}(x)
\]
at every sample.
\end{lemma}

\begin{proof}
The Gaussian measure and the space of polynomials of degree at most
\(k\) are invariant under the two unitary changes of basis. Thus
truncation commutes with these changes. For each rotation the
resulting equivariance holds everywhere by polynomiality and full
support. Work componentwise in the vector entries. In the \(L,R\)
block each \(X_i\) is a map from the right space to the left and
each \(X_i^*\) goes in the opposite direction. Polarize the
homogeneous terms in the entries and conjugate entries, viewing
the conjugate variables with their indices interchanged as \(X_i^*\).
The symmetric multilinear coefficients, including the dual output
indices, are invariant tensors for the two unitary groups. Indeed
the action preserves the bidegrees and the polarized coefficients
are unique.

We recall the elementary invariant argument in the range needed
here. Central phases force equal numbers of indices and dual indices
in each space. On one space with \(q\) such pairs the invariants
are endomorphisms commuting with every \(U^{\otimes q}\). For
\(q=0\) these are scalars. Otherwise differentiation and complex
linearity give commutation with the infinitesimal action of all
complex matrices. Exponentiation and polar decomposition give
commutation with \(G^{\otimes q}\) for all invertible \(G\).
Here \(q\le k+1\le d\). Diagonal matrices force the image of
\(e_1\otimes\cdots\otimes e_q\) to be a linear combination of
permutations of this tuple. The same combination works on every
independent ordered tuple by a change of basis and then on every
tuple by density. Thus permutations span the commutant. Applying
this to the two spaces successively leaves just pairings of an
index with a dual index of the same type.

Each resulting contraction consists of closed cycles and one open
path joining the two external indices. The cycles give scalar traces
at the sample. The path alternates between the two spaces, so its
endpoints force odd length, at most \(k\). The reverse tag block
exchanges endpoints and has the same parity. For example, degree
three permits both \(X_iX_j^*X_l\) and
\(X_i\Tr(X_j^*X_l)\). Substituting the linear combinations of
the \(S_i\) for the arrows proves the assertion. The independent
actions on the two spaces exclude the empty path which a single
conjugation would allow.
\end{proof}

Pointwise best approximation gives
\(\E|f-P_k f|^2\le\|f-f_{\le k}\|^2\). In particular the traces
from closed cycles need no separate size estimate. By orthogonality
and \eqref{eq:agreement}--\eqref{eq:cuts}, for an absolute \(C_1\),
\begin{equation}\label{eq:sample}
 \E\left[\sum_{k<K}(1-|P_k(X)f(X)|^2)
                  +N|f(X)-h(X)|^2\right]\le C_1Ns_0 .
\end{equation}

\subsection{Wick polynomials and the common suffix rule}
Let \(\mathcal F\) have orthonormal basis \(e_w\) over all words on
\(p\) letters, including the empty word \(\varnothing\). Write
\(\widetilde w\) for reversal. The left and right creation operators
\(L_i,R_i\) prepend and append \(i\), respectively. Put
\(s_i=L_i+L_i^*\). Define the Wick polynomials by
\[
 W_\varnothing=1,\qquad W_i=s_i,\qquad
 W_{ijv}=s_i W_{jv}-\delta_{ij}W_v .
\]
The recursion and \(L_i^*L_j=\delta_{ij}I\) give
\begin{equation}\label{eq:wick}
 W_{i_1\cdots i_j}=\sum_{a=0}^j
 L_{i_1}\cdots L_{i_a} L_{i_{a+1}}^*\cdots L_{i_j}^* .
\end{equation}
In fact multiplying by \(L_i^*\) cancels the first creation when
present, giving the term subtracted by the recursion. Hence
\(W_w e_\varnothing=e_w\), \(W_w^*=W_{\widetilde w}\).
Triangularity in the monomials makes the \(W_w\) a polynomial basis
preserving parity.

The product identity we need is the free Wick contraction formula
of Biane and Speicher \cite[Proposition 5.3.3]{BS}, also stated by
Kemp, Nourdin, Peccati and Speicher \cite[Proposition 1.25]{KNPS}.
For words in an orthonormal real alphabet it takes the form
\begin{equation}\label{eq:wickproduct}
 W_v W_u^*=\sum_{\substack{u=u'z\\v=v'z}} W_{v'\widetilde{u'}} .
\end{equation}
Indeed apply \eqref{eq:wick} to \(e_{\widetilde u}\). Each possible
number of annihilations removes a common suffix \(z\), possibly
empty. Equality on the vacuum implies a formal polynomial identity
by the basis property, so \eqref{eq:wickproduct} also holds after
substitution of finite Hermitian matrices. The quantitative
estimate for a nontracial state in Section~\ref{sec:cost} will use
this product rule together with a second, commuting coefficient
family.

\begin{lemma}[Fixed word moments]\label{lem:gaussianmoments}
For fixed \(p\) and any fixed polynomial \(Q\) in the letters,
\[
 \tau_d(Q(S))\longrightarrow
 \ip{e_\varnothing}{Q(s)e_\varnothing}
 \quad\text{in probability as }d\to\infty .
\]
In particular the normalized Hilbert--Schmidt Gram matrix of each
fixed list of distinct \(W_w(S)\) converges in probability to identity.
\end{lemma}

\begin{proof}
The \(S_i\) are centered Gaussian matrices with
\[
 \E(S_i)_{ab}(S_j)_{ce}=\delta_{ij}\delta_{ae}\delta_{bc}/d,
\]
by substitution in the independent real coordinates. Hermiticity
then gives independence across colors \(i\). In the expected
normalized trace of a word of length \(2l\), the Gaussian pairing
rule follows by differentiating the Gaussian moment generating
function. Each pairing \(\pi\) matching colors contributes
\[
 d^{\,\#\mathrm{cycles}(\gamma\pi)-l-1},\qquad
 \gamma=(1\,2\,\cdots\,2l).
\]
Indeed each starting index is identified with the ending index of
its partner. These are exactly the identifications along cycles of
\(\gamma\pi\). A transposition splits or joins cycles. To reach the
maximum \(l+1\) every transposition must split. Two crossing chords
taken first would give a split followed by a join. Conversely a
noncrossing pairing attains the maximum, as one sees by removing
adjacent pairs successively. These leading pairings are counted
by the vacuum expectation, since each annihilation must cancel
the most recent unmatched creation of the same color. Odd lengths
give zero expectation on both sides.

For the variance take a second, conjugate trace, reversing its
word. Pairings internal to the two traces cancel against the
product of means. A connecting transposition taken first joins
the two initial cycles, costing two powers of \(d\) compared with
all splits. Thus the variance is \(O(d^{-2})\) at each fixed word.
The constant word is immediate. Linearity gives the polynomial
assertion and \(W_w e_\varnothing=e_w\) gives the Gram limit.
\end{proof}

\subsection{Extracting two contractions}\label{sec:gns}
Fix \(N,m\) and \(1\le K\le N\). Suppose arbitrarily large \(d\)
admit a strategy of deficit at most \(s_*\) in \eqref{eq:twirl}.
Both the partition and the strategy, including the auxiliary space,
may change with \(d\). We transfer the sample bound to a pair of
operators on words by taking a subsequence of vector states.

Along a sequence \(d\to\infty\) choose one sample in each dimension
where the bracket in \eqref{eq:sample} is at most \(2C_1Ns_*\)
and all the moment limits of Lemma~\ref{lem:gaussianmoments} hold
along the sequence. To do so, enumerate the monomials. At step
\(l\) take \(d\) large enough that the first \(l\) moment tests with
tolerance \(1/l\) hold on a set of probability greater than \(3/4\).
By Markov's inequality the cost bound holds on a set of probability
at least \(1/2\), and almost surely when \(s_*=0\).

At these samples set \(W_w=W_w(S)\) temporarily. Take the partial
normalized trace over the \(d\) index in each tag block to define
two-by-two arrays of operators
\begin{equation}\label{eq:coeff}
 a_w^{(d)}=(\tau_d\otimes{\rm id})(W_w^* A),\qquad
 b_w^{(d)}=(\tau_d\otimes{\rm id})(\overline{W_w}^{\,*} D_B).
\end{equation}
On normalized Hilbert--Schmidt space with the tag and auxiliary
factors, left multiplication by \(A\) acts on the row index and
these factors, leaving the column index fixed. It is a contraction.
Its matrix element from \(I\) to \(W_w\) is \(a_w^{(d)}\). The
same holds for \(b_w^{(d)}\) with the conjugate words. Thus both
array norms are at most \(\tau_d(W_w^*W_w)^{1/2}\), bounded along
the sequence for each fixed word. Taking adjoints reverses the
word, and the entries commute across families, including adjoints.

We give the state construction to handle varying Hilbert spaces.
Extract a subsequence on which the vector expectations of all
monomials in the entries and their adjoints converge. There are
only countably many and each is bounded separately. The limits
define a unital positive functional \(\varphi\) on the free
\(*\)-algebra of entry symbols. Use the Gelfand--Naimark--Segal
construction, quotienting polynomials by the null space of
\(\varphi(P^*P)\) and completing. Let \(\Omega\) be the class of
\(1\). For a generator \(x\) with bound \(B_x\) along the sequence,
\[
 \varphi(P^*x^*xP)\le B_x^2\varphi(P^*P)
\]
by passage to the limit. Left multiplication therefore descends
to a bounded operator. The adjoint and commutation relations hold
on every polynomial vector and hence on the completed space,
again called \(\HH\). Write \(a_w,b_w\) for the resulting arrays.
In particular \(a_{\widetilde w}=a_w^*\) and
\(b_{\widetilde w}=b_w^*\). The state need not be tracial.

\begin{lemma}\label{lem:wordop}
The following matrices define self-adjoint contractions on
\(\mathcal F\otimes\C^2\otimes\HH\).
\begin{equation}\label{eq:wordop}
 Z_{u,v}=\sum_{\substack{u=u'z\\v=v'z}} a_{u'\widetilde{v'}},
 \qquad
 T_{u,v}=\sum_{\substack{u=u'z\\v=v'z}} b_{u'\widetilde{v'}} .
\end{equation}
\end{lemma}

\begin{proof}
For left multiplication by \(A\) between the finite-dimensional
words \(W_v,W_u\) the matrix element is
\[
 (\tau_d\otimes{\rm id})(W_u^* A W_v)
 =(\tau_d\otimes{\rm id})(W_v W_u^* A)
 =\sum_{\substack{u=u'z\\v=v'z}} a_{u'\widetilde{v'}}^{(d)} .
\]
Only a scalar matrix was moved around the partial trace. The last
identity uses \eqref{eq:wickproduct} and the star in \eqref{eq:coeff}.
For instance \(u=12,v=342\) give \(W_{34221}+W_{341}\) in
\eqref{eq:wickproduct} and \(a_{12243}+a_{143}\) in \(Z_{u,v}\).
Conjugating the scalar basis gives the calculation for \(T\).

For a finite list \(J\) of distinct words let \(G_J\) denote its
scalar Gram matrix. The map sending coordinate vectors to these
words, tensored with identity on the other factors, has squared
norm \(\|G_J\|\). Thus the matrix of the displayed elements on
\(J\) is self-adjoint of norm at most \(\|G_J\|\). Test its squared
norm inequality on lists of polynomial vectors in the state
construction. The limit has bound one by Gram convergence. The
same holds on the completed space by density. All finite sections
therefore give a consistent Hermitian form bounded by one on
unit vectors of finite support. This gives the asserted operators.
\end{proof}

Write \(\Gamma e_w=(-1)^{|w|}e_w\) on words. Replace \(Z\) by
\((Z-\Gamma Z\Gamma)/2\) and similarly for \(T\). These are still
self-adjoint contractions and satisfy \eqref{eq:wordop} with the
even coefficients set to zero, since deleting the common suffix
twice preserves total parity. Use \(Z,T,a_w,b_w\) henceforth for
these odd parts. With \(i,l\) ranging over the two tags, put
\begin{align}
 \alpha_j&=\frac12\sum_{|w|=j}\sum_{i,l}\|(a_w)_{il}\Omega\|^2,
 & b&=1-\sum_{j\ge0}\alpha_j,\label{eq:massword}\\
 \eta^2&=\frac12\sum_{w,i,l}
     \|((a_w)_{il}-(b_w)_{il}^*)\Omega\|^2,
 &\mathcal E_K&=Kb+\sum_{j\ge1}\min(j,K)\alpha_j .\label{eq:wordcost}
\end{align}
Here \(b\ge0\) because \(\sum_j\alpha_j\) is the squared norm of
the vacuum column of \(Z\) on \(\Omega\), averaged over input tags.
The corresponding bound for \(T\) and word reversal make \(\eta\)
finite.

\begin{proposition}\label{prop:transfer}
Under the preceding hypothesis of arbitrarily large dimensions,
the extracted operators satisfy
\begin{equation}\label{eq:transferred}
 \mathcal E_K+N\eta^2\le2C_1Ns_* .
\end{equation}
\end{proposition}

\begin{proof}
For the odd words of length at most \(k\), the Wick basis spans
\(\mathcal O_k\) by triangularity. In each tag block let \(z\)
list the vector overlaps with these words. The squared norm of
the projection is
\(\ip z{(G_J^{-1}\otimes I)z}\) for large \(d\). Here
\(G_J^{-1}\to I\) and the finitely many overlaps are bounded.
For \(f\) the overlaps are the entries of \(a_w^{(d)}\) applied to
the vector of the strategy. Thus \(|P_k f|^2\) tends to
\(\sum_{j\le k}\alpha_j\) after averaging over tags. For \(h\)
the overlaps use the adjoints of the individual entries of
\(b_w^{(d)}\), since
\[
 \frac1d\sum_{a,c}\overline{(W_w)_{ac}}\,(D_B)_{ia,lc}^*
   =\left(\frac1d\sum_{a,c}(W_w)_{ac}(D_B)_{ia,lc}\right)^* .
\]
This explains the conjugated basis in \eqref{eq:coeff}.

In the sample bound replace \(|f-h|^2\) by the squared norm of
its projection onto any fixed finite list of odd Wick words.
Pass to the limit first and then exhaust the odd words. This
gives \(\eta^2\) for the disagreement. The other term tends to
\[
 \sum_{k<K}\left(1-\sum_{j\le k}\alpha_j\right)
   =Kb+\sum_{j\ge1}\min(j,K)\alpha_j .
\]
The term \(Kb\) counts all mass missing from the limiting odd
column, including any lost in taking the limit. This proves
\eqref{eq:transferred}.
\end{proof}

\section{The cost of the empty word}\label{sec:cost}

We prove an estimate for arbitrary odd self-adjoint contractions
of the form \eqref{eq:wordop}. Their array entries commute across
the two families, \(a_{\widetilde w}=a_w^*\),
\(b_{\widetilde w}=b_w^*\), and \(\Omega\) is any common unit
vector. All constants are independent of the alphabet and of
\(\HH\).

\begin{proposition}[Length cost for odd contractions]\label{prop:length}
With \eqref{eq:massword}--\eqref{eq:wordcost}, there are absolute
constants \(c_0,c_1>0\) such that for every sufficiently large
integer \(K\),
\begin{equation}\label{eq:length}
 K^2\eta\le c_0\quad\Longrightarrow\quad
               \mathcal E_K\ge c_1\log K .
\end{equation}
\end{proposition}

If even coefficients were allowed, \(Z=T=I\) would have perfect
agreement and all its mass at length zero, hence zero cost.
To see how oddness prevents this, we compare an operator with the
copies of itself on words with prescribed last letter.

\subsection{Removing a common last letter}
Let \(P\) project onto the vacuum \(e_\varnothing\), and let
\(\Pi_l\) project onto the words of length \(l\), suppressing
identities on the other factors. Put
\[
 \sigma(D)=\sum_{i=1}^p R_i D R_i^*,\qquad C_D=D-\sigma(D).
\]
The isometries \(R_i\) have orthogonal ranges. Thus \(\sigma\) is
a multiplicative \(*\)-map with \(\sigma(I)=I-P\).
In \eqref{eq:wordop}, \(\sigma(Z)\) subtracts from \(Z\) exactly
the terms with nonempty common suffix, leaving
\begin{equation}\label{eq:lastletter}
 (C_Z)_{u,v}=a_{u\widetilde v}.
\end{equation}
The same identity holds for \(T\) and for every Wick polynomial
with its own coefficient arrays by \eqref{eq:wick}.

Define \(Z_j=\sum_{|w|=j} W_w\otimes a_w\), now using the Wick
operators on \(\mathcal F\). Each split in \eqref{eq:wick} with
\(l\) annihilations replaces the initial \(l\) letters by a prefix
of length \(j-l\) and vanishes on shorter words. Summed with the
coefficients at this split, the map on prefixes is exactly
\(\Pi_{j-l} C_Z\Pi_l\), leaving each remaining suffix unchanged.
The copies for distinct suffixes are orthogonal, and the block has
norm at most two. We get
\begin{equation}\label{eq:degreebound}
 \|Z_j\|\le2(j+1).
\end{equation}

\subsection{Smoothing and a commuting right action}
For \(0<r<1\) the series \(Z(r)=\sum_j r^j Z_j\) converges in
norm by \eqref{eq:degreebound}. We claim that \(\|Z(r)\|\le1\).
Double the alphabet, with a new copy \(i'\) of each letter \(i\).
Decompose words into their initial string of old letters and the
entire tail starting at the first new letter, allowing an empty
tail. On each subspace with given tail use the same copy of \(Z\)
on the initial string. The direct sum is a contraction. Compress
it by the isometry which fixes the vacuum and on words of length
\(l\) is the \(l\)-th tensor power of
\[
 e_i\longmapsto r e_i+\sqrt{1-r^2}\,e_{i'} .
\]
In \eqref{eq:wick} every creation or removal of an old letter
contributes \(r\) after compression, and the inner product on the
untouched suffix is preserved. Thus a word of length \(j\) acquires
the factor \(r^j\). This calculation for polynomials suffices for
\(Z\) because between fixed words \(u,v\), even after the isometry,
\eqref{eq:wordop} involves only lengths at most \(|u|+|v|\).
This proves the claim. Entrywise convergence and the uniform norm
bound give weak operator convergence to \(Z\) as \(r\uparrow1\).
The same statements hold for \(T\), with homogeneous terms \(T_j\).

Use a second tag and write
\[
 \xi=e_\varnothing\otimes\Phi_2\otimes\Omega,\qquad
 \Phi_2=2^{-1/2}(\ket{1,1}+\ket{2,2}),\qquad
 \|D\|_v=\|D\xi\|.
\]
Here \(D\) acts on words, the first tag and \(\HH\). Thus
\(\|D\|_v^2\) measures its squared vacuum column on \(\Omega\),
averaged over the input tags. Let \(T^R\) act on the second tag
instead, conjugating \(T\) on words by the \emph{linear} unitary
\(e_w\mapsto e_{\widetilde w}\). Its output on \(\xi\) at
\((w,i,l)\) is
\((b_{\widetilde w})_{li}\Omega/\sqrt2=(b_w)_{il}^*\Omega/\sqrt2\).
Consequently
\begin{equation}\label{eq:right}
 \|(Z-T^R)\xi\|=\eta,\qquad [Z,T^R]=[Z_j,T^R]=0 .
\end{equation}
For commutation, the left fields \(L_i+L_i^*\) commute with the
right fields \(R_j+R_j^*\). The only possible errors are
\([L_i^*,R_j]=\delta_{ij}P\) and \([L_i,R_j^*]=-\delta_{ij}P\),
which cancel. The coefficient entries commute across parties and
the two tags are distinct. This proves commutation for polynomials,
then for the norm-convergent series and finally for the weak limits
taken one variable at a time.

\subsection{Approximation at one scale}
For a sufficiently large integer \(n\le K\) put \(L=n^2\) and set
\begin{align}
 \rho_j&=\ee^{-j/n}\mathbf1_{\{j\le L\}},\qquad
 X=\sum_j\rho_j Z_j,\qquad E=I-X^2,\label{eq:truncated}\\
 M_n&=nb+\sum_{j\ge1}\min\{n,j^{3/2}/\sqrt n\}\,\alpha_j .
 \label{eq:scalecost}
\end{align}
In this section \(X\) denotes a polynomial on words. It is odd
and self-adjoint. The tail bound from \eqref{eq:degreebound} is
\(\sum_{j>n^2}2(j+1)\ee^{-j/n}=O(n^3\ee^{-n})\), by geometric
summation. Hence \(\|X\|\le2\) by the contraction estimate at
\(r=\ee^{-1/n}\). With \(\Delta=\|X-Z\|_v\) we have
\begin{align}
 \Delta^2&=\sum_j(1-\rho_j)^2\alpha_j
   \le\sum_j\min\{(j/n)^2,1\}\alpha_j\le M_n/n,\label{eq:delta}\\
 \|E\|_v&\le\sqrt b+3\Delta+3\eta .\label{eq:ev}
\end{align}
The first line uses orthogonal vacuum words and
\(x^2\le x^{3/2}\) on \([0,1]\). For the second,
\((I-Z^2)^2\le I-Z^2\) gives \(\|I-Z^2\|_v\le\sqrt b\).
In \(X^2-Z^2=X(X-Z)+(X-Z)Z\) the first term costs at most
\(2\Delta\) on \(\xi\). In the other term use \eqref{eq:right}
to write
\[
 (X-Z)Z\xi=(X-Z)(Z-T^R)\xi+T^R(X-Z)\xi .
\]
This costs at most \(3\eta+\Delta\). The right action is important
because a bound on \((X-Z)\xi\) alone says little about its action
on \(Z\xi\).

\subsection{Graded cancellation in a vector state}\label{sec:graded}
Use indices \(a=(u,i)\) of words and tags, with \(|a|=|u|\).
For matrices of finite word support define
\[
 [D]_2^2=\frac12\sum_{a,b'}\|D_{ab'}\Omega\|^2,\qquad
 \mathcal S(D)=\frac12\sum_a(-1)^{|a|}\ip{\Omega}{D_{aa}\Omega}.
\]
Left multiplication satisfies \([BD]_2\le\|B\|[D]_2\) by acting
on each column. We cannot use graded cyclicity of \(\mathcal S\).
For example, on two indices of lengths zero and one, take an odd
self-adjoint matrix \(Q\) with \(Q_{01}=\ket0\bra1\) on an
auxiliary qubit and \(Q_{10}=Q_{01}^*\). Repeat on both tags and
take \(\Omega=\ket0\). The two diagonal entries of \(Q^2\) are
the projections onto \(\ket0,\ket1\), so \(\mathcal S(Q^2)=1\).

For a Wick polynomial \(J=\sum_w W_w\otimes j_w\), the entries
of \(C_J\) have both word lengths at most \(\deg J\). At column
length \(l\), each word of length at least \(l\) occurs once in
\eqref{eq:lastletter}, split just before its last \(l\) letters.
Thus
\begin{equation}\label{eq:column}
 [C_J\Pi_l]_2^2
 =\frac12\sum_{|w|\ge l,i,h}\|(j_w)_{ih}\Omega\|^2
 \le\|J\|_v^2,\qquad
 [C_J]_2\le\sqrt{1+\deg J}\,\|J\|_v .
\end{equation}
Products below involving a finitely supported factor and these
polynomial shifts have finite word support because the shifts
change length by a bounded amount.

Write \(C=C_X\), \(H=X+\sigma(X)\). By multiplicativity,
\begin{equation}\label{eq:anticommutator}
 CH+HC=2(X^2-\sigma(X^2))=2(P-C_E).
\end{equation}
To exploit the vacuum term put \(D=C^2H\). Both \(C,H\) have
operator norm at most four. The two orders of multiplication obey
\begin{align*}
 [D^*]_2=[HC^2]_2&\le\|H\|\|C\|[C]_2,\\
 [D]_2=[C^2H]_2&\le\|C\|\big(2+2[C_E]_2+\|H\|[C]_2\big).
\end{align*}
For the second inequality first replace \(CH\) using
\eqref{eq:anticommutator} and use \([P]_2=1\).
Since \(\deg E\le2L\) and \(\|E\|\le5\), \eqref{eq:column}
now gives
\begin{equation}\label{eq:bothorders}
 [D]_2+[D^*]_2\lesssim\sqrt{L+1},
\end{equation}
where \(\lesssim\) suppresses an absolute constant.

Use the second family to form the commuting mirror
\(X'=\sum_j\rho_j T_j\), \(C'=C_{X'}\), with the original order of
words. Here it is the \emph{entries} of \(C'\) that commute with
those of \(D\) and their adjoints. For \(a=(u,i)\), \(b'=(v,l)\)
and \(w=v\widetilde u\), we have
\[
 C_{b'a}=\rho_{|w|}(a_w)_{li},\qquad
 C'_{ab'}=\rho_{|w|}(b_{\widetilde w})_{il}
         =\rho_{|w|}(b_w)_{li}^* .
\]
The transpose interchanges both the words and the tags. For a
fixed word \(w\) the choices of \(v,u\) are exactly its
\(|w|+1\) cuts, including both endpoints. Hence
\begin{equation}\label{eq:mirror}
 \begin{aligned}
 \frac12\sum_{a,b'}\|(C_{b'a}-C'_{ab'})\Omega\|^2
 &=\frac12\sum_{w,i,l}(|w|+1)\rho_{|w|}^2
       \|((a_w)_{li}-(b_w)_{li}^*)\Omega\|^2\\
 &\le (L+1)\eta^2 .
 \end{aligned}
\end{equation}

Expand \(\mathcal S(CD+DC)\), interchanging the summation indices
in the \(DC\) term. Nonzero entries of \(C\) have opposite row and
column parities. Using \(C=C^*\), we obtain the sum with weights
\((-1)^{|a|}/2\) of
\[
 \ip{C_{b'a}\Omega}{D_{b'a}\Omega}
       -\ip{D_{b'a}^*\Omega}{C_{ab'}\Omega}.
\]
Replace the two vectors involving \(C\) by \(C'_{ab'}\Omega\)
and \(C'_{b'a}\Omega\), respectively. Since \(C'=C'^*\), the
new difference is exactly
\[
 \ip{\Omega}{[C'_{b'a},D_{b'a}]\Omega}=0 .
\]
Cauchy--Schwarz, \eqref{eq:mirror} and \eqref{eq:bothorders} bound
the total error by
\[
 \sqrt{L+1}\,\eta\big([D]_2+[D^*]_2\big)\lesssim (L+1)\eta .
\]
No factor counting the letters or auxiliary dimensions occurs.
Now \(CD+DC=C^2(CH+HC)\), and \(CP=XP\), since
\(\sigma(X)P=0\). The sign at the vacuum is positive, so
\eqref{eq:anticommutator} gives
\begin{equation}\label{eq:vacuum}
 \|X\|_v^2=\mathcal S(C^2P)
 \le|\mathcal S(C^2 C_E)|+O((L+1)\eta).
\end{equation}

For a check of this sign take a single letter, \(X=s_1/2\) with
identity on the tags, and an identical mirror. In the length basis
\(C=(\ket0\bra1+\ket1\bra0)/2\) and \(E=3I/4-W_{11}/4\).
The entries of \(C_E\) at \(00,11\) are \(3/4,-1/4\), respectively.
Thus \(\mathcal S(C^2 C_E)=(3/4+1/4)/4=1/4=\|X\|_v^2\).

\subsection{Summing over lengths and scales}
\begin{proof}[Proof of Proposition~\ref{prop:length}]
Estimate the diagonal sum in \eqref{eq:vacuum} by column length.
Self-adjointness of \(C^2,C_E\) turns each entry into a pairing of
two columns on \(\Omega\). By Cauchy--Schwarz and \eqref{eq:column},
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 |\mathcal S(C^2 C_E)|
 &\le\sum_{l\ge0}[C^2\Pi_l]_2[C_E\Pi_l]_2
    \le4\|E\|_v R_n,\\
 R_n&=\sum_{l\ge0}
        \left(\sum_{j\ge l}\ee^{-2j/n}\alpha_j\right)^{1/2}.
 \end{aligned}
\end{equation}
Indeed \([C^2\Pi_l]_2\le4[C\Pi_l]_2\), and in \([C\Pi_l]_2^2\)
each word of length \(j\ge l\) contributes with weight \(\rho_j^2\).
We claim \(R_n^2\lesssim n M_n\). To see this, take
\(w_l=\sqrt{(l+1)/n}\,\ee^{l/n}\). Weighted Cauchy--Schwarz gives
\[
 R_n^2\le
 \left(\sum_{l\ge0}w_l^{-1}\right)
 \sum_{j\ge1}\alpha_j\ee^{-2j/n}\sum_{l=0}^j w_l .
\]
The first sum is \(O(n)\) by integral comparison. Since
\(\alpha_0=0\) only \(j\ge1\) matters, and then
\[
 \ee^{-2j/n}\sum_{l=0}^j w_l
 \le (j+1)^{3/2}\ee^{-j/n}/\sqrt n
 \lesssim\min\{n,j^{3/2}/\sqrt n\}.
\]
For the first bound inside the minimum use boundedness of
\(x^{3/2}\ee^{-x}\). This proves the claim.

By \eqref{eq:delta}--\eqref{eq:ev},
\(\|E\|_v\lesssim\sqrt{M_n/n}+\eta\). Combining
\(|1-\|X\|_v^2|=|\ip{\xi}{E\xi}|\le\|E\|_v\) with
\eqref{eq:vacuum} and \eqref{eq:weighted} yields
\begin{equation}\label{eq:onecost}
 1\lesssim \sqrt{M_n/n}+\eta+M_n+\eta\sqrt{nM_n}+(n^2+1)\eta .
\end{equation}
For \(M_n\le1\) and \(n\le K\), the terms containing \(\eta\)
are \(O(c_0)\) under the hypothesis of \eqref{eq:length}. Taking
\(c_0\) sufficiently small proves \(M_n\ge c_2>0\) for every
\(n_0\le n\le K\), with \(n_0,c_2\) absolute.

Sum over powers of two in this interval. In \eqref{eq:scalecost}
the terms \(nb\) contribute at most \(2Kb\). For a fixed \(j\),
the sum of \(n\) over \(n\le j\) is at most \(2\min(j,K)\).
On \(j<n\le K\) the terms \(j^{3/2}/\sqrt n\) decrease geometrically
from a first term at most \(j\), and this range occurs only for
\(j<K\). Consequently
\[
 \log K\lesssim
 \sum_{\substack{n_0\le n\le K\\ n\ {\rm dyadic}}} M_n
 \lesssim Kb+\sum_{j\ge1}\min(j,K)\alpha_j=\mathcal E_K .
\]
This is \eqref{eq:length}. The power \(3/2\) in the weight allows
the same low degree to be summed over all higher scales at bounded
total cost relative to its degree.
\end{proof}

\section{The sharp converse and a finite-dimensional check}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Choose an absolute \(\gamma>0\) with \(2C_1\gamma<c_1/9\), using
\eqref{eq:sample} and Proposition~\ref{prop:length}. For a sufficiently
large integer \(N\) put
\[
 s_*=\gamma\frac{\log N}{N},\qquad K=\lfloor N^{1/8}\rfloor .
\]
Fix any \(m\). Suppose arbitrarily large \(d\) admit a finite
partition for which \(\omega_{\qc}^*(M)>1-s_*\). A strict
violation supplies an actual strategy of deficit less than \(s_*\),
even when the supremum is unattained. Proposition~\ref{prop:transfer}
then gives
\[
 \mathcal E_K\le2C_1\gamma\log N,\qquad
 K^2\eta\le N^{1/4}\sqrt{2C_1\gamma\log(N)/N}.
\]
The second bound tends to zero as \(N\) grows, uniformly in \(m\).
For large \(N\) it is at most \(c_0\) and
\(\log K\ge(\log N)/9\). Proposition~\ref{prop:length} contradicts
the first bound. Thus for each such \(N\) and each fixed \(m\),
all sufficiently large \(d\) give
\begin{equation}\label{eq:uniform}
 \omega_{\qc}^*(M)\le1-\gamma\log(N)/N
 \qquad\text{for every finite partition.}
\end{equation}

Choose \(m\) as in Lemma~\ref{lem:gramgame}, then \(d\) above both
thresholds, and finally the partition giving \eqref{eq:relaxed}.
To impose trace norm one, divide \(M\) by
\(\|M\|_1\in[1-3/N,1]\). This preserves or improves the relaxation
and leaves a commuting deficit at least
\[
 1-\frac{1-\gamma\log(N)/N}{1-3/N}
 =\frac{\gamma\log N-3}{N-3}\ge\frac{\gamma\log N}{2N}
\]
for sufficiently large \(N\). The normalized matrix again defines
a finite game by spectral decomposition. Taking
\(N=\lceil3/\eps\rceil\) gives \eqref{eq:example} for every
sufficiently small \(\eps\). The inclusions following
Theorem~\ref{thm:D} and the upper bounds of Theorem~\ref{thm:A}
complete the proof.
\end{proof}

\subsection{A check using the Schmidt coefficients}\label{sec:schmidt}
For finite entanglement one can recover the bound in
\eqref{eq:uniform} with a possibly different constant using only
the case \(\eta=0\) of Proposition~\ref{prop:length}. We give the
argument because a direct change of all the error terms to a
square-root loss would miss the logarithmic order.

First let \(F\) be any measurable equivariant contraction as in
\eqref{eq:twirl} on the \(d\) register and an auxiliary of finite
dimension \(r\). Use \(\|F\|_2^2=\E(\tau_d\otimes\tau_r)(F^*F)\)
and write \(F_j\) for its Hermite degrees. For fixed sufficiently
large \(K\) and fixed \(m\), all sufficiently large \(d\) satisfy
\begin{equation}\label{eq:flat}
 K(1-\|F\|_2^2)+\sum_j\min(j,K)\|F_j\|_2^2\ge c\log K
\end{equation}
uniformly in \(r,F\). Indeed take \(B=\overline F\) on the other
half of \(\Phi_r\). Then \(f=h\) pointwise by
\((Z\otimes I)\Phi_r=(I\otimes Z^\tp)\Phi_r\) for each auxiliary
entry, also on the reversed tag block. The two tag directions have
equal degree norms, so \(\|f_j\|^2=\|F_j\|_2^2\). By
Lemma~\ref{lem:pointwise} the left side of \eqref{eq:flat} bounds
the expected sum of projection deficits in \eqref{eq:sample}
directly. If it were below \((c_1/4)\log K\) along \(d\to\infty\),
the sample selection and extraction of Section~\ref{sec:gns}
would give \(\eta=0\), \(\mathcal E_K\le(c_1/2)\log K\),
contradicting \eqref{eq:length}.

Now compress a finite strategy to Schmidt bases with amplitudes
\(\lambda_i\ge0\), \(\sum_i\lambda_i^2=1\). In \eqref{eq:twirl}
the auxiliary blocks of \(F\) and \(\overline B\) of indices \(i,l\)
and Hermite degree \(j\) pair with weights
\(\lambda_i\lambda_l\ee^{-j/N}\). This follows by expanding the
shared vector and conditioning on \(X\). Applying
\(2\Real\ip xy\le\|x\|^2+\|y\|^2\) to these pairings shows that
for a score \(1-s\), one entire family \(G=F\) or \(G=\overline B\)
satisfies
\[
 \sum_{i,l,j}\lambda_i\lambda_l\ee^{-j/N}u_{ilj}\ge1-s,\qquad
 u_{ilj}=\E\tau_d\big((G_{il})_j^*(G_{il})_j\big).
\]
Both choices transform like \(F\). By contractivity and orthogonality
of degrees, each row sum over \(l,j\) and each column sum over \(i,j\)
is at most one. Thus the mass with weights \(\lambda_i\lambda_l\)
lies between \(1-s\) and \(1\), by the arithmetic-geometric mean
inequality. Its loss from the multipliers \(1-\ee^{-j/N}\) is at
most \(s\). Also
\[
 \sum_{i,l,j}(\lambda_i-\lambda_l)^2 u_{ilj}\le2s,\qquad
 \sum_{i,l,j}(\lambda_i+\lambda_l)^2 u_{ilj}\le4 .
\]
Decreasing \(\lambda_i\lambda_l\) to
\(\min(\lambda_i^2,\lambda_l^2)\) costs at most \(\sqrt{2s}\)
in mass, by Cauchy--Schwarz and
\[
 \lambda_i\lambda_l-\min(\lambda_i^2,\lambda_l^2)
 \le\tfrac12(\lambda_i+\lambda_l)|\lambda_i-\lambda_l|.
\]
This change can only decrease the degree penalty.

Compress \(G\) to the indices with \(\lambda_i^2\ge a\). These
compressions remain equivariant contractions. Apply \eqref{eq:flat}
and integrate against the rank of the compression times \(\dd a\)
for \(a>0\), omitting empty levels. This is a probability measure,
and the rank cancels the normalized auxiliary trace, giving exactly
the minimum weights on each block. Since
\(\min(j,K)\le N(1-\ee^{-j/N})/(1-\ee^{-1})\) for \(K\le N\),
we obtain
\[
 c\log K\le K(s+\sqrt{2s})+Ns/(1-\ee^{-1}).
\]
At \(K=\lfloor\sqrt N\rfloor\) the right side is
\(O(Ns+\sqrt{Ns})\), forcing \(s\ge c'\log(N)/N\) for large \(N\).
The general commuting conclusion used \eqref{eq:mirror} in place
of any Schmidt decomposition.

\section{Rounding on the original question spaces}\label{sec:unentangled}

We now prove Theorem~\ref{thm:B}. The main step improves two
approximately agreeing contractions without any auxiliary pair.
All vector estimates use the single state in \eqref{eq:purify}.
We make no tracial assumption on either of its question marginals.

\subsection{Agreement and the reference sign}
For sufficiently small \(\eps>0\) take an expansion
\eqref{eq:nc} with \(\Real\Tr(MK)\ge1-2\eps\). For a matrix \(a\)
write \(\Real a=(a+a^*)/2\) and \(\Imag a=(a-a^*)/(2\ii)\).
Replace each pair \(a_i,b_i\) by
\[
 (\Real a_i,\Real b_i),\qquad (\Imag a_i,-\Imag b_i).
\]
The tensor becomes \((K+K^*)/2\), preserving the real score since
\(M=M^*\). Also
\((\Real a)^2+(\Imag a)^2=(aa^*+a^*a)/2\), so each square sum is
at most \(I\). On each side append the positive square root of
its deficit paired with zero. Denote the resulting Hermitian
families by \(A_i,B_i\).

Extend Bob's matrices by the reference sign, putting
\(B'_i=B_i\otimes J\) and leaving spectator identities implicit.
For this section write \(\av{Z}=\ip{\psi}{Z\psi}\) and
\[
 D=\sum_i A_i B'_i,\qquad
 \sum_i A_i^2=\sum_i (B'_i)^2=I .
\]
The two families commute across sides, \(D\) is a Hermitian
contraction, and \(s\av D\ge1-2\eps\) by \eqref{eq:transition}.
In particular \(1\ge s\ge1-2\eps\) and
\begin{equation}\label{eq:eta}
 \eta^2:=\sum_i\norm{(A_i-B'_i)\psi}^2
        =2-2\av D\le4\eps .
\end{equation}
Bob's odd matrices will have the form \(T_0\otimes J\), and his
even matrices the form \(T_0\otimes I\), with \(T_0\) acting on
\(\B\) alone. These labels record a chosen factorization even if
\(J=I\). The reference sign only converts agreement into a game
score. The player will use the question matrix \(T_0\).

For Hermitian contractions \(S\) on \(\A\) and \(T=T_0\otimes J\)
on Bob's side, define
\begin{equation}\label{eq:deficit}
 P=I-S^2,\quad Q=I-T^2,\quad
 g=\tfrac12\av{P+Q},\qquad d=\eta+\norm{(S-T)\psi}.
\end{equation}
Here \(g\) denotes the current scalar deficit. Its relevance is
the identity
\begin{equation}\label{eq:score}
 \Tr(M(S\otimes T_0))=s\av{ST}
    =s\left(1-g-\tfrac12\norm{(S-T)\psi}^2\right).
\end{equation}

\begin{proposition}[Improvement of the two contractions]\label{prop:improve}
There are absolute constants \(c_0,c_1>0\), \(C_0\ge1\) with the
following property. Whenever \(g>0\) and \(d\le c_0g^4\), there are
Hermitian contractions \(S',T'=T'_0\otimes J\) of the same form
with
\begin{equation}\label{eq:update}
 g'\le g-c_1g^8,\qquad d'\le C_0d .
\end{equation}
\end{proposition}

\subsection{Isolating odd words}
Put \(U=S\sqrt{2I-S^2}\), \(V=T\sqrt{2I-T^2}\). Then
\(U^2+P^2=V^2+Q^2=I\), and \(V\) is odd while \(Q\) is even.
The scalar functions \(x\sqrt{2-x^2}\) and \(1-x^2\) have derivative
bounded in absolute value by two for \(|x|\le1\). Simultaneous
spectral calculus for \(S,T\) gives
\begin{equation}\label{eq:lipschitz}
 \norm{(U-V)\psi}+\norm{(P-Q)\psi}\le4d .
\end{equation}
Consider the two operators
\begin{equation}\label{eq:L}
 L_\pm=\tfrac14(2I\pm D\pm UV+PQ).
\end{equation}
They are positive contractions. Indeed \(D\) is a contraction, as is
\(\pm UV+PQ\) by multiplying the row \((\pm U,P)\) by the column
\((V,Q)^\tp\). All products across sides are self-adjoint. Moreover,
\begin{align}
 4(I-L_+)&=I-D+\tfrac12\big((U-V)^2+(P-Q)^2\big),\label{eq:plus}\\
 4(I-L_-)&=I+D+\tfrac12\big((U+V)^2+(P-Q)^2\big).\label{eq:minus}
\end{align}
In particular \(\av{I-L_+}\le C d^2\).

\begin{lemma}\label{lem:odd}
For a sufficiently large absolute \(K_0\), let \(m\) be the least
even integer at least \(K_0g^{-4}\). Under the hypotheses of
Proposition~\ref{prop:improve}, with \(c_0\) sufficiently small,
\begin{equation}\label{eq:odd}
 \left\langle PQ\psi,\frac{L_+^m-L_-^m}{2}PQ\psi\right\rangle
     \ge c g^4 .
\end{equation}
\end{lemma}

\begin{proof}
First suppose \(\av P\ge g\). Then \(u=P^2\psi=(I-U^2)\psi\)
satisfies \(\ip{\psi}u\ge g^2\) by Cauchy--Schwarz.
For a vector \(v\) put \(a^2=\ip v{(I-L_-)v}\). We claim
\begin{equation}\label{eq:negative}
 |\ip vu|\le C(a+d\|v\|).
\end{equation}
By \eqref{eq:minus} and \((I+D)^2\le2(I+D)\), both
\(\|(I+D)v\|\) and \(\|(U+V)v\|\) are at most \(\sqrt8\,a\).
Likewise \(\|(I-D)\psi\|\le\eta\) by \eqref{eq:eta}. In
\(2\ip v\psi\) put \(I+D\) on \(v\) and \(I-D\) on \(\psi\).
For the other term use
\[
 2\ip v{U^2\psi}
   =\ip{(U+V)v}{U\psi}+\ip{Uv}{(U-V)\psi}.
\]
The mixed terms cancel since \(U\) commutes with \(V\).
Subtracting and using \eqref{eq:lipschitz} proves
\eqref{eq:negative}.

Take \(v=L_-^{m/2}w\) for any unit \(w\).
The bound \((1-x)x^m\le1/(m+1)\) on \([0,1]\) gives
\[
 \|L_-^{m/2}u\|\le C(m^{-1/2}+d).
\]
On the other hand \((1-x^{m/2})^2\le m(1-x)\) on the same
interval. Thus \(\|(I-L_+^{m/2})\psi\|\le C\sqrt m\,d\) by
\eqref{eq:plus}. Testing \(L_+^{m/2}u\) against \(\psi\) yields
\[
 \|L_+^{m/2}u\|\ge g^2-C\sqrt m\,d.
\]
As \(0<g\le1\), we have \(K_0 g^{-4}\le m\le(K_0+2)g^{-4}\).
Choose \(K_0\) large and then \(c_0\) small so that the first norm is
at most \(g^2/4\) and the second at least \(3g^2/4\). Half the
difference of their squared norms is at least \(g^4/4\).

Replacing \(u\) by \(PQ\psi\) changes this last quadratic form by
at most \(2\|(P-Q)\psi\|\), since the operator and both vectors
have norm at most one. Decrease \(c_0\) again to absorb this error.
If \(\av P<g\), then \(\av Q\ge g\). Use \(u=Q^2\psi\) and the
identity for \(2\ip v{V^2\psi}\) with \(U,V\) exchanged. The same
bounds follow and \(\|(Q^2-PQ)\psi\|\le\|(Q-P)\psi\|\).
\end{proof}

The paired letters below have square sums \(I\) on each side.
The third column specifies their parities.
\[
 \begin{array}{ccc}
 \text{Alice}&\text{Bob}&\text{parity}\\ \hline
 I/\sqrt2&I/\sqrt2&0\\
 A_i/2&B'_i/2&1\\
 U/2&V/2&1\\
 P/2&Q/2&0
 \end{array}
\]
For a word \(w\) of length \(m\) let \(C_w,E_w\) be the ordered
products of its Alice and Bob letters. Parity is summed modulo two.
The sum of the products of the paired letters is \(L_+\), and
negating terms of parity one gives \(L_-\). Expanding in order
and commuting only across sides gives
\begin{equation}\label{eq:word}
 L_+^m=\sum_w C_w E_w,\qquad
 \frac{L_+^m-L_-^m}{2}=\sum_{w\ {\rm odd}}C_w E_w .
\end{equation}
The estimate needed for the second operator is its quadratic form
on \(PQ\psi\), as supplied by Lemma~\ref{lem:odd}.
Moving the Alice product to the other side of the inner product gives
\[
 \ip{PQ\psi}{C_w E_w PQ\psi}
   =\ip{P C_w^*P\psi}{Q E_w Q\psi}.
\]
Taking real parts and using \(2\Real\ip xy\le\|x\|^2+\|y\|^2\)
therefore gives
\begin{equation}\label{eq:mass}
 \sum_{w\ {\rm odd}}\big(\|P C_w^*P\psi\|^2+\|Q E_w Q\psi\|^2\big)
       \ge c g^4 .
\end{equation}
Each full word list has both Grams equal to \(I\). For the column
Gram sum first over the first letter in \(C_w^*C_w\), then proceed
in order. For the row Gram start with the last letter. The same
argument works for \(E_w\). In particular,
\begin{equation}\label{eq:worderr}
 \sum_w\|(C_w^*-E_w)\psi\|^2
   =2-2\av{L_+^m}\le 2m\av{I-L_+}\le C m d^2 .
\end{equation}
Reversal of all words interchanges each product with its adjoint
because the letters are Hermitian. It gives the same estimate for
\(C_w-E_w^*\). Both estimates remain upper bounds on restriction
to odd words. This is the reason for the position of the adjoint in
\eqref{eq:mass} and \eqref{eq:worderr}.

\subsection{Choosing a bounded perturbation}
For each odd word split \(C_w^*,E_w\) into their paired Hermitian
real parts and their paired Hermitian imaginary parts. Here the
imaginary parts have the \emph{same} sign, since we estimate
differences of actions on a vector. Write the resulting pairs as
\(X_j,Y_j\). Each \(Y_j\) has the factor \(J\). For every matrix
\(Z\) and vector \(v\) the parallelogram identity gives
\[
 \|(\Real Z)v\|^2+\|(\Imag Z)v\|^2
 =\tfrac12(\|Zv\|^2+\|Z^*v\|^2).
\]
Apply this also to \(Z=P C_w^*P,\ Q E_w Q\), and \(C_w^*-E_w\).
Taking the average of the two Grams for the square sums, and
using \eqref{eq:mass} and both versions of \eqref{eq:worderr},
we obtain
\begin{align}
 &\sum_j X_j^2\le I,\quad \sum_j Y_j^2\le I,\quad
 \sum_j\|(X_j-Y_j)\psi\|^2\le C m d^2,\label{eq:split}\\
 &\sum_j\big(\|P X_j P\psi\|^2+\|Q Y_j Q\psi\|^2\big)
      \ge c_2 g^4\label{eq:splitmass}
\end{align}
for an absolute \(c_2>0\).

Take independent standard real Gaussians \(z_j\) and put
\(X=\sum_j z_jX_j,\ Y=\sum_j z_jY_j\), with the same coefficients.
Set \(Z_0=\|PXP\psi\|^2+\|QYQ\psi\|^2\) and \(\mu=\E Z_0\).
Independence gives
\[
 \mu\ge c_2 g^4,\qquad \E\|(X-Y)\psi\|^2\le C m d^2 .
\]
The random variable \(Z_0\) is a positive real quadratic form in
the Gaussian vector. After orthogonal diagonalization it has the
law of \(\sum_j t_j z_j^2\) with \(t_j\ge0\). Thus
\(\E Z_0^2=\mu^2+2\sum_j t_j^2\le3\mu^2\). By Cauchy--Schwarz,
\[
 \mu/2\le \E[Z_0\mathbf1_{\{Z_0\ge\mu/2\}}]
 \le(\E Z_0^2)^{1/2}\Pr(Z_0\ge\mu/2)^{1/2}.
\]
The event \(Z_0\ge\mu/2\) therefore has probability at least \(1/12\).

We bound clipping errors on the specified vectors. Let
\(R_X=\sum_j X_j^2\le I\). In the fourth moment the only nonzero
terms come from paired indices, with three pairings when all indices
coincide because \(\E z_j^4=3\). Hence
\begin{equation}\label{eq:fourth}
 \E X^4=R_X^2+\sum_i X_i R_X X_i+
                    \sum_{i,j}X_i X_j X_i X_j\ \le 3I .
\end{equation}
The first two terms are at most \(I\) apiece. The last sum is
self-adjoint, and its quadratic form at \(v\) pairs the lists
\(X_j X_i v\) and \(X_i X_j v\). Each has squared norm sum
\(\sum_i\ip{X_i v}{R_X X_i v}\le\|v\|^2\). This proves the bound
by Cauchy--Schwarz. The same proof gives \(\E Y^4\le3I\).

For \(B=K_1 g^{-2}\) let
\(\clip_B(x)=\max(-B,\min(x,B))\), and write
\(X'=\clip_B(X),\ Y'=\clip_B(Y)\). The scalar inequality
\((x-\clip_B(x))^2\le x^4/B^2\) and \eqref{eq:fourth} imply
\[
 \E\big(\|P(X-X')P\psi\|^2+\|Q(Y-Y')Q\psi\|^2\big)\le6/B^2 .
\]
For example, one may discard the left \(P\) and apply the operator
bound to \(P\psi\). As \(X,Y\) commute across sides, the scalar
Lipschitz bound for clipping on their joint spectrum also gives
\(\|(X'-Y')\psi\|\le\|(X-Y)\psi\|\). Oddness of clipping ensures
that \(Y'\) still factors as a question matrix times \(J\), by
restricting to the two sign subspaces of \(J\).

Choose \(K_1\) large enough that by Markov's inequality the
probability that the squared clipping loss exceeds \(c_2g^4/32\)
is less than \(1/24\). Choose an absolute \(K_2\) so that the
probability of \(\|(X'-Y')\psi\|>K_2\sqrt m\,d\) is also less than
\(1/24\). When \(d=0\) the latter error vanishes almost surely.
Both bounds thus hold for some sample with \(Z_0\ge\mu/2\).
The triangle inequality in the direct sum of the two vector spaces
gives, for this sample,
\begin{align}
 \|P X' P\psi\|^2+\|Q Y' Q\psi\|^2
   &\ge (1/\sqrt2-1/\sqrt{32})^2c_2g^4,\label{eq:clipmass}\\
 \|(X'-Y')\psi\|&\le K_2\sqrt m\,d.\label{eq:clipagree}
\end{align}

\begin{proof}[Proof of Proposition~\ref{prop:improve}]
For a common sign \(\sigma\in\{-1,1\}\) set
\begin{equation}\label{eq:perturb}
 S'=S+\frac{\sigma}{2B}P X'P,\qquad
 T'=T+\frac{\sigma}{2B}Q Y'Q .
\end{equation}
The perturbation on Alice's side lies between \(-P^2/2\) and
\(P^2/2\). Since \(P^2/2\le P/2\le I\pm S\), both signs preserve
contractivity. The last inequality follows from
\(I\pm S-P/2=(I\pm S)^2/2\). The analogous bound holds for Bob,
and \(T'\) has the required odd form. Choose the sign making the
combined linear term in
\((\|S'\psi\|^2+\|T'\psi\|^2)/2\) nonnegative. The quadratic gain
is the left side of \eqref{eq:clipmass} divided by \(8B^2\), at
least \(c_1g^8\).

For disagreement use the exact identity
\begin{align*}
 (P X'P-Q Y'Q)\psi
  &=P X'(P-Q)\psi-Q Y'(Q-P)\psi\\
  &\hspace{12mm}+PQ(X'-Y')\psi .
\end{align*}
It replaces the rightmost deficit factor on each side and uses
\(QX'=X'Q\), \(PY'=Y'P\). The first two terms cost at most
\(2B\|(P-Q)\psi\|\) together. After division by \(2B\),
\eqref{eq:lipschitz} and \eqref{eq:clipagree} bound the increase
in \(d\) by \(C(1+\sqrt m/B)d\). The ratio is bounded because
\(m\le(K_0+2)g^{-4}\) and \(B=K_1g^{-2}\).
This proves \eqref{eq:update}.
\end{proof}

\subsection{Stopping the iteration}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Start with \(S=T=0\), so \(g=1,d=\eta\), and fix a target
\(0<r<1/2\). While \(g\ge r\) apply Proposition~\ref{prop:improve}.
A step reaching zero stops immediately. Otherwise convexity of
\(x^{-7}\) gives
\[
 (g')^{-7}-g^{-7}\ge7g^{-8}(g-g')\ge7c_1 .
\]
Before the last update \(g^{-7}\le r^{-7}\), so at most
\(C r^{-7}\) steps are needed, including the last. Since each step
multiplies \(d\) by at most \(C_0\), induction validates all updates
and gives \(d\le c_0r^4\) at exit provided
\begin{equation}\label{eq:stop}
 \eta\exp(C' r^{-7})\le c_0r^4
\end{equation}
for a sufficiently large absolute \(C'\). Choose
\(r=K_3 L_\eps^{-1/7}\) with \(C'/K_3^7<1/4\). By \eqref{eq:eta}
the left side of \eqref{eq:stop} is at most
\(2\sqrt\eps\,(2/\eps)^{1/4}=O(\eps^{1/4})\).
For all sufficiently small \(\eps\), this is at most \(c_0r^4\)
and \(r<1/2\).

At exit \(g<r\), so \eqref{eq:score} and \(s\ge1-2\eps\) give
bias at least \(1-Cr\) for the two question contractions \(S,T_0\).
Choosing one pair of observables from their independent sign
decompositions gives at least this value. All random choices have
been fixed, and the pair acts on the original question spaces.
Enlarge \(C\) to cover the remaining interval up to \(\eps=1/2\)
using \(\omega\ge0\). Lemma~\ref{lem:embed} gives the maximally
entangled premise. For a fixed game with either premise equal to
one, let \(\eps\downarrow0\). The two sets of finite-dimensional
observables are compact and the bias is continuous, so the value one
is attained.
\end{proof}

\subsection{Two boundary checks}
In dimension three take
\[
 A_{ij}=\frac{\ii}{\sqrt2}
        (\ket i\bra j-\ket j\bra i),\qquad
 B_{ij}=A_{ij}^\tp\qquad(1\le i<j\le3).
\]
Each \(A_{ij}^2\) is half the sum of the two associated diagonal
units. Both square sums are identity, and
\((A_{ij}\otimes I)\Phi_3=(I\otimes B_{ij})\Phi_3\).
Every real linear combination of the \(A_{ij}\) is skew-symmetric
under transpose and has zero determinant in this odd dimension.
Its kernel has normalized trace at least \(1/3\), even for perfectly
agreeing input families. A one-step estimate requiring uniformly
small spectral mass around zero would fail here.

In dimension one take \(A_1=B'_1=1\) and \(S=T=0\). Then \(D=1\),
\(P=Q=1\), \(U=V=0\). Formula~\eqref{eq:L} gives
\(L_+=1,L_-=1/2\). Thus \eqref{eq:word} gives odd mass
\((1-2^{-m})/2\) even when \(m\) is even. Using only odd letters
would give zero for every such length.

\section{Binary affine tests on quantum questions}\label{sec:affine}

In Buscemi's semiquantum games \cite{Buscemi} the referee can encode
classical labels in local quantum states. Here the hidden index can
specify an arbitrary joint state \(\rho_j\), including correlations
between the questions. The acceptance set \(F_j\) is fixed by that
index before the players answer.

\subsection{One augmented XOR game}
Every affine line in \(\F_2^2\) has one defining equation, which is a
parity check or a unary check. For a singleton use the two equations
prescribing its individual bits. Choose one defining equation
uniformly. For the whole plane use a tautology. With the original
questions and measurements the random equation fails with probability
at most the original failure, since a winning pair satisfies every
one of the equations. Conversely, for any fixed measurements,
\begin{equation}\label{eq:union}
 \Pr[\text{original failure}]\le
         2\Pr[\text{random equation fails}] .
\end{equation}
This follows for a singleton from the union bound on its two failure
events. The same pair of measurements is used for both events.

Adjoin a one-dimensional dummy question, orthogonal to the real
space, on each side. With probability \(1/2\) run the random equation
as follows.
\begin{itemize}
\item For parity keep \(\rho_j\) and its required product sign.
\item For Alice's unary equation take the partial trace over Bob's
question and send Bob his dummy. Use the prescribed sign for Alice
as the required product. Do the symmetric operation for Bob's unary
equation.
\item For the tautology send two dummies with positive product.
\end{itemize}
With the other probability \(1/2\), send two dummies with positive
product, independently of \(j\). The signed average \(M_{\rm aug}\)
of these density matrices has \(\|M_{\rm aug}\|_1\le1\).

Extend each original observable by identity on the dummy block.
For a unary test, tracing out the unused question gives the original
marginal, since the sum of the unused player's effects is identity.
The additional dummy test always succeeds. Section~\ref{sec:embedding}
permits first dilating binary measurements in the commuting model.
In particular, in supremum,
\begin{equation}\label{eq:augment}
 \omega_{\os}(M_{\rm aug})\ge\omega_{\qc}^*(M_{\rm aug})\ge p_{\qc},
 \qquad
 \omega_{\nc}(M_{\rm aug})\ge\omega_{\me}^*(M_{\rm aug})\ge p_{\me}.
\end{equation}
Indeed a failure of at most \(\eps/2\) in the augmented game is
bias at least \(1-\eps\). These inequalities are valid by approximation
when the original supremum is not attained.

\subsection{Removing two dummy observables}
We prove that a finite entangled strategy of augmented failure
\(\beta\) yields an original strategy of failure at most
\(C\sqrt\beta\). Since every augmented question state is block
diagonal in real and dummy questions, compress each player to these
blocks. This keeps the score and gives Hermitian contractions.
Choose blockwise observable extrema for the total score. Let \(A,B\)
denote the real observables, \(A_0,B_0\) the dummy observables on
the auxiliaries, and take a pure shared vector, purifying on one side
if necessary. Extend \(A_0,B_0\) by identity on the real questions.

For every index \(j\), write \(v_j\) for a purification of the
original \(\rho_j\) tensored with the shared vector. For a product
observable \(R\) and desired sign \(s\),
\[
 \|(R-sI)v_j\|^2=2-2s\ip{v_j}{Rv_j}
                =4\Pr[\text{observed product differs from }s].
\]
Use the original question and random equation distribution for
expectations in this subsection. For parity, Alice's unary and Bob's
unary checks put \(R=AB,AB_0,A_0B\), respectively. The last two
errors on \(v_j\) equal the errors for the partially traced questions.
Count tautologies as contributing zero. Accounting for the two
halves of the augmented game gives
\begin{equation}\label{eq:dummy}
 \E\|(R-sI)v_j\|^2\le8\beta,\qquad
 \|(A_0B_0-I)v_j\|^2\le8\beta\quad\text{for every }j .
\end{equation}
The last expression depends only on the auxiliary state.

Set \(U=AA_0,\ V=BB_0\), two local unitaries. For parity,
\(UV=AB A_0B_0\), so the triangle inequality bounds the error for
\(UV\) by the sum of the two errors in \eqref{eq:dummy} before
squaring. For the unary equations use
\begin{align*}
 \|(U-sI)v_j\|&\le\|(A_0-B_0)v_j\|+\|(AB_0-sI)v_j\|,\\
 \|(V-sI)v_j\|&\le\|(B_0-A_0)v_j\|+\|(A_0B-sI)v_j\|.
\end{align*}
Here \(\|(A_0-B_0)v_j\|=\|(A_0B_0-I)v_j\|\) by multiplying
by \(A_0\). No two same-party factors were interchanged. Writing
\(W=UV,U,V\) in the three cases gives
\begin{equation}\label{eq:unitaryerror}
 \E\|(W-sI)v_j\|^2\le32\beta .
\end{equation}

\subsection{A common angle}
Choose \(\theta\) uniformly in \([-\pi/4,\pi/4]\), and take the
observables
\begin{equation}\label{eq:angles}
 A_\theta=\sgn\Real(\ee^{\ii\theta}U),\qquad
 B_\theta=\sgn\Real(\ee^{-\ii\theta}V).
\end{equation}
For joint eigenvalues \(\ee^{\ii x},\ee^{\ii y}\), put
\(y_0=\arg s-x\), where \(\arg 1=0\) and \(\arg(-1)=\pi\).
At \(y_0\), \(\cos(y_0-\theta)=s\cos(x+\theta)\). Thus the two
signs have the required product except at a null set of angles.
Move \(y_0\) to \(y\) along a shortest arc of length \(a\le\pi\).
The second sign changes only if a cosine zero is crossed. As
\(\theta\) varies over an interval of length \(\pi/2\), the range
swept out has length at most \(3\pi/2\). At most two zeros occur
there, and for each, the set of angles leading to a crossing has
length at most \(a\). Hence the probability of failure is at most
\(4a/\pi\). The chord estimate
\[
 2\sin(a/2)=|\ee^{\ii(x+y)}-s|\ge2a/\pi
\]
bounds that probability by \(2|\ee^{\ii(x+y)}-s|\). For a unary
equation compare its phase directly with \(\arg s\), since
\(\cos\theta>0\) throughout the chosen interval. The same bound
then uses \(|\ee^{\ii x}-s|\) or \(|\ee^{\ii y}-s|\).

Integrate first in the joint spectral measure of \(U,V\) at \(v_j\)
and then over the equations. Cauchy--Schwarz and
\eqref{eq:unitaryerror} bound the mean equation failure by
\(2\sqrt{32\beta}\). Fix a single angle attaining at most this
average. The unary probabilities are the marginals for the same
two observables \eqref{eq:angles} on the original question, so
\eqref{eq:union} completes the removal of the dummies.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For the commuting premise, \eqref{eq:augment} and
Theorem~\ref{thm:A} yield finite strategies of augmented failure
\(\beta\le C\eps L_\eps+\delta\) for every \(\delta>0\). The
preceding construction and then \(\delta\downarrow0\) prove the
first conclusion. In fact the premise
\(\omega_{\os}(M_{\rm aug})\ge1-\eps\) suffices.

Under the maximally entangled premise use \eqref{eq:augment} and
Theorem~\ref{thm:B} to get an unentangled augmented strategy of
failure at most \(C L_\eps^{-1/7}\). Compress to blocks and take
observable extrema once more. Now the dummy observables are scalar
signs. For sufficiently small \(\eps\) they must agree, since
disagreement would cost at least \(1/2\) on the extra test alone.
Multiply both real observables by this common sign. This preserves
all parities and reproduces both unary conventions exactly. The
probability \(1/2\) of running the random equation and
\eqref{eq:union} cost a combined factor of at most four. Larger
errors are absorbed by increasing \(C\). At zero error take the
limit in the first conclusion and use compactness of the two
question observable sets in the second.
\end{proof}

\subsection{The three-pair obstruction}\label{sec:sieve}
A nonempty solution set of affine equations in two bits has size
\(2^{2-r}\), where \(r\) is the rank of the linear part. Conversely
every singleton, every pair of distinct points and the whole plane
is affine. Thus among nonempty predicates the three-pair sets are
exactly the excluded ones. More strongly, if a random affine test
accepts each of three specified pairs with probability one, then
with probability one it accepts all three simultaneously. It must
therefore be the whole plane almost surely and cannot reject the
fourth pair with positive probability. This rules out the random
affine equation reduction with perfect completeness for such a
predicate. It leaves open other reductions and the corresponding
near-one implications for general binary predicates. A hidden
classical index also does not encode arbitrary incompatible referee
measurements chosen after the answers arrive.

\section{Perfect correlations and norming functionals}\label{sec:harris}

We compare the endpoint of Theorem~\ref{thm:A} with the argument
in Harris \cite[Theorem 6 and Corollary 7]{Harris} and its subsequent
formulation in \cite{HarrisThesis}. All references to proof steps and
page numbers of \cite{Harris} in this section concern
\textbf{arXiv:1706.02349v1}.

\subsection{The two assertions}
For equal question dimension \(n\), let \(B_{\qc}(n,n)\) consist
of the tensors \eqref{eq:commuting} for commuting unitary matrices,
allowing non-Hermitian unitaries. Let \(B_{\qa}(n,n)\) be the closure
of the corresponding finite tensor-product unitary correlations.
We use the norms of Harris and Paulsen \cite{HP} with these unit
balls. Write \(\|\cdot\|_{\min}\) for the usual operator norm of a
matrix on \(\C^n\otimes\C^n\), and use a superscript \(*\) on a
norm for its dual norm. Under the pairing \(f_M(X)=\Tr(MX)\),
\(\|f_M\|_{\min}^*=\|M\|_1\), by the singular value decomposition.

Suppose \(M=M^*\), \(\|M\|_1=1\) and
\(\|f_M\|_{\qc}^*=1\). Lemma~\ref{lem:embed} applied to unitary
correlations gives \(\omega_{\os}(M)=1\). By
Theorem~\ref{thm:A}, finite-dimensional observable strategies have
bias tending to one. Their tensors lie in the operator norm unit
ball in a fixed finite-dimensional space. A convergent subsequence
has limit \(X\in B_{\qa}(n,n)\) with \(\Tr(MX)=1\). This proves
\(\|f_M\|_{\qa}^*=1\), as well as the perfect-strategy conclusion
in the approximate model. The same argument applies to every game with a perfect
commuting strategy, since a perfect score forces \(\|M\|_1=1\).
In particular it proves the assertion numbered (5) in Theorem 6
and that numbered (3) in Corollary 7 of \cite{Harris}.

By \cite[Theorem 4.6]{HP}, equality \(B_{\qa}(n,n)=B_{\qc}(n,n)\)
for every \(n\ge2\) is equivalent to a positive answer to Connes'
embedding problem. Ji, Natarajan, Vidick, Wright and Yuen
\cite[pp.~6, 12--14]{JNVWY} give a negative answer. Harris later
proved the equivalence concerning equality of all biases in his
thesis \cite[Theorem 4.2.2 and Corollary 4.2.3]{HarrisThesis} and
posed the corresponding perfect-strategy equivalence as
\cite[Problem 4.2.4]{HarrisThesis}. Combining the external results
\cite{HP,JNVWY} with the preceding paragraph answers
\cite[Problem 4.2.4]{HarrisThesis} in the negative and shows that
the implications \((5)\Rightarrow(2)\) in Theorem 6 and
\((3)\Rightarrow(1)\) in Corollary 7 of \cite{Harris} fail. The
separate assertion about equality of biases for \emph{all} games is
untouched by this endpoint argument. The rounding theorems above use
neither external result.

\subsection{A two-coordinate counterexample to the scaling step}
On page~9 of \cite{Harris} the proof of Theorem 6 starts with a
self-adjoint \(X\) satisfying
\(\|X\|_{\min}=\|X\|_{\qc}=1<\|X\|_{\qa}\).
Separation gives a functional \(f\) with
\[
 \|f\|_{\qa}^*=1<|f(X)|\le\|f\|_{\min}^* .
\]
The scaling step requires simultaneous normalization
\begin{equation}\label{eq:norming}
 |f(X)|=\|f\|_{\min}^*=1,\qquad \|f\|_{\qa}^*<1 .
\end{equation}
The ratio \(|f(X)|/\|f\|_{\min}^*\) is unchanged by nonzero scalar
multiplication. For some pairs of norms the inequality
\(|f(X)|<\|f\|_{\min}^*\) is strict for every separator.

Indeed, on \(\C^2\) use the model norms
\[
 \|(x,y)\|_{\min}=\|(x,y)\|_{\qc}=\max(|x|,|y|),\qquad
 \|(x,y)\|_{\qa}=\max(|x|,4|y|).
\]
At \(X=(1,1/2)\) the first two norms equal one and the last equals
two. The functional \(f(x,y)=4y\) has \(\|f\|_{\qa}^*=1\) and
\(f(X)=2\). For any \(f(x,y)=ax+by\), independent choices of phase
give dual norms \(|a|+|b|\) and \(|a|+|b|/4\), respectively.
Equality \(1=|a+b/2|\le|a|+|b|/2\le|a|+|b|=1\) forces \(b=0\).
Every norming functional at \(X\) therefore has \(\|f\|_{\qa}^*=1\).
This disproves the abstract inference even if one may reselect the
functional. Taking a phase and a Hermitian part after scaling
cannot supply the absent norming functional. We next check the actual family of matrix witnesses.

\subsection{The diagonal witnesses in the preprint}
Let \(u_1,\ldots,u_n\) be unitaries in a unital \(C^*\)-algebra
with tracial state \(\tau\), and set
\[
 y_{ij}=\tau(u_i u_j^*),\qquad Y=\diag_{i,j}(y_{ij}),\qquad
 W(Y)=\begin{pmatrix}
 0&0&0&Y\\0&0&0&0\\0&0&0&0\\Y^*&0&0&0
 \end{pmatrix}.
\]
These are the diagonal matrices on page~9 and the corner from
Lemma 5 of \cite{Harris}, in tag order \(00,01,10,11\).
For clarity, \(Y\) is a commuting correlation. Complete the algebra
in the inner product \(\ip ab=\tau(a^*b)\) after quotienting out
zero-length vectors. Left multiplication by \(u_i\) and right
multiplication by \(u_j^*\) are commuting unitaries there, by
unitarity and traciality. Taking the two diagonal matrices of these
operators and the vector of the identity realizes \(Y\).
In particular \(|y_{ij}|\le1\), with \(y_{ii}=1\).

\begin{proposition}\label{prop:witness}
For \(X=W(Y)\), every linear functional with
\(\|f\|_{\min}^*=|f(X)|=1\) satisfies \(\|f\|_{\qa}^*\ge1\).
\end{proposition}

\begin{proof}
The \(y_{ij}\) are the inner products of the unit vectors
\(e_i=u_i^*\) in the preceding Hilbert space. Equality
\(|y_{ij}|=1\) holds precisely for proportional vectors.
Choose one unit representative \(e\) in each proportionality class
and write \(e_i=\overline{\lambda_i}e\) within that class. Then
\(\lambda_i\overline{\lambda_j}=y_{ij}\) on every pair of modulus
one. Put \(L=\diag_i(\lambda_i)\), \(R=\diag_j(\overline{\lambda_j})\),
and \(Z=L\otimes R\). Both \(Z,Y\) and their respective adjoints
agree on the coordinate span where \(|y_{ij}|=1\).

For \(\zeta\in\{1,\ii\}\) take the two local unitaries
\[
 A_\zeta=\begin{pmatrix}0&\zeta L\\\bar\zeta L^*&0\end{pmatrix},
 \qquad
 B_\zeta=\begin{pmatrix}0&\bar\zeta R\\\zeta R^*&0\end{pmatrix}.
\]
Their products \(A_\zeta\otimes B_\zeta\) have common corner
blocks \(Z,Z^*\). The other two nonzero blocks carry factors
\(\zeta^2,\bar\zeta^2\) and cancel on averaging. Hence \(W(Z)\)
is a finite tensor-product correlation, obtained by controlling
the choices on the two halves of \(\Phi_2\). It belongs to
\(B_{\qa}(2n,2n)\). The same averaging with the diagonal matrices
of left and right multiplication in place of \(L,R\) realizes
\(W(Y)\) in \(B_{\qc}(2n,2n)\). Indeed all entries commute across
sides, and the upper and lower corner coefficients are \(y_{ij}\)
and \(\overline{y_{ij}}\), respectively. Since
\[
 X^*X=\diag(YY^*,0,0,Y^*Y),
\]
\(W(Z)\) agrees with \(X\) on \(\ker(I-X^*X)\).

By singular value decomposition of the trace representative write
\(f(T)=\sum_k t_k\ip{v_k}{Tw_k}\), where \(v_k,w_k\) are unit
vectors, \(t_k>0\) and \(\sum_k t_k=1\). From
\[
 1=|f(X)|\le\sum_k t_k\|Xw_k\|\le1
\]
we obtain \(\|Xw_k\|=1\) for every \(k\). Positivity of \(I-X^*X\)
puts each \(w_k\) in its kernel. Thus \(f(W(Z))=f(X)\), proving
the assertion.
\end{proof}

This computation excludes a norming separator of the form
\eqref{eq:norming} on these witnesses independently of the rounding
proof. The journal reference and DOI in \cite{Harris} identify the
published article. Comparison of the full journal text remains open
here. We attribute the specific scaling step only to
\textbf{arXiv:1706.02349v1} of \cite{Harris}.

\subsection*{Open questions}
It remains open here whether \(\omega_{\nc}\ge1-\eps\) forces
\(\omega\ge1-O(\sqrt\eps)\) uniformly in the question dimension.
The lower bound in Theorem~\ref{thm:D} is compatible with this rate.
The optimal global Grothendieck ratios in the Regev--Vidick
comparisons also remain open here. The number of odd words and the
sizes of the auxiliary groups leave efficient near-one rounding open.
An effective bound on the question dimensions of the games in
\eqref{eq:example} is another open problem for this construction.
For games on quantum questions with a three-pair acceptance set,
Section~\ref{sec:sieve} only excludes a particular exact reduction.
The near-one comparisons for those predicates remain open here.

\subsection*{Use of generative AI}
The author used generative AI for mathematical exploration,
proof checking and writing, and takes responsibility for this paper.


\begin{thebibliography}{99}
\raggedright

\bibitem{BS}
P. Biane and R. Speicher,
\href{https://doi.org/10.1007/s004400050194}{\emph{Stochastic calculus
with respect to free Brownian motion and analysis on Wigner space}},
Probab. Theory Related Fields \textbf{112} (1998), 373--409.

\bibitem{Buscemi}
F. Buscemi, \emph{All entangled quantum states are nonlocal},
\arxiv{1106.6095v6} (2011, revised 2012).

\bibitem{QCOMP-DS}
S. Chen, \emph{Log-free quantum interactive compression, direct sum
and the limits of local simulation}, companion manuscript (2026).

\bibitem{CHTW}
R. Cleve, P. H{\o}yer, B. Toner and J. Watrous,
\emph{Consequences and limits of nonlocal strategies},
\arxiv{quant-ph/0404076v2} (2004, revised 2010).

\bibitem{CLP}
R. Cleve, L. Liu and V. I. Paulsen,
\emph{Perfect embezzlement of entanglement},
\arxiv{1606.05061v1} (2016).

\bibitem{CJPP}
T. Cooney, M. Junge, C. Palazuelos and D. P\'erez-Garc\'ia,
\emph{Rank-one quantum games}, \arxiv{1112.3563v2}
(2011, revised 2013).

\bibitem{Harris}
S. J. Harris,
\href{https://doi.org/10.1063/1.5001930}{\emph{Connes' embedding
problem and winning strategies for quantum XOR games}},
J. Math. Phys. \textbf{58} (2017), 122203,
\href{https://doi.org/10.1063/1.5001930}{doi:10.1063/1.5001930}.
Version cited for the proof discussion, \arxiv{1706.02349v1} (2017).

\bibitem{HarrisThesis}
S. J. Harris,
\href{https://hdl.handle.net/10012/14793}{\emph{Unitary correlation
sets and their applications}}, Ph.D. thesis, University of Waterloo,
2019.

\bibitem{HP}
S. J. Harris and V. I. Paulsen,
\emph{Unitary correlation sets}, \arxiv{1612.02791v2}
(2016, revised 2018).

\bibitem{JNVWY}
Z. Ji, A. Natarajan, T. Vidick, J. Wright and H. Yuen,
\emph{\(\mathrm{MIP}^*=\mathrm{RE}\)}, \arxiv{2001.04383v4}
(2020, revised 2026).

\bibitem{KNPS}
T. Kemp, I. Nourdin, G. Peccati and R. Speicher,
\emph{Wigner chaos and the fourth moment},
Ann. Probab. \textbf{40} (2012), 1577--1635,
\arxiv{1009.3949v2}.

\bibitem{LTW}
D. Leung, B. Toner and J. Watrous,
\emph{Coherent state exchange in multi-prover quantum interactive
proof systems}, \arxiv{0804.4118v2} (2008, revised 2011).

\bibitem{NRV}
A. Naor, O. Regev and T. Vidick,
\href{https://doi.org/10.4086/toc.2014.v010a011}{\emph{Efficient
rounding for the noncommutative Grothendieck inequality}},
Theory Comput. \textbf{10} (2014), 257--295,
\arxiv{1210.7656v2}.

\bibitem{RVG}
O. Regev and T. Vidick,
\emph{Elementary proofs of Grothendieck theorems for completely
bounded norms}, \arxiv{1206.4025v1} (2012).

\bibitem{RV}
O. Regev and T. Vidick, \emph{Quantum XOR games},
\arxiv{1207.4939v1} (2012).

\bibitem{vDH}
W. van Dam and P. Hayden, \emph{Embezzling entangled quantum states},
\arxiv{quant-ph/0201041v1} (2002).

\end{thebibliography}
\end{document}